%% file: main.tex
\documentclass[11pt]{article}
\usepackage[letterpaper,margin=1in,headheight=14pt,footskip=30pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,microtype,xcolor,fancyhdr}
\usepackage{graphicx}
\usepackage{float}

\definecolor{ink}{HTML}{14465B}
\definecolor{link}{HTML}{006861}
\usepackage[bookmarks=true,bookmarksopen=false,colorlinks=true,linkcolor=link,urlcolor=link,citecolor=link]{hyperref}
\newcommand{\revisiondate}{17 December 2026}
\theoremstyle{definition}
\newtheorem{definition}{Definition}
\usepackage{xspace}
\newcommand{\GL}{\textsf{Glauber dynamics}\xspace}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}
\newtheorem{proposition}{Proposition}
\newtheorem{corollary}{Corollary}
\newcommand{\E}{\mathbb E}
\newcommand{\TV}{\mathrm{TV}}
\newcommand{\KL}[2]{D_{\mathrm{KL}}(#1\Vert #2)}
\newcommand{\1}{\mathbf 1}
\newcommand{\Var}{\operatorname{Var}}

\newcommand{\ssroot}{https://github.com/KeShih/proper-coloring-rapid-mixing/blob/1d16bbff8e1a0b9b97e504be4b5ae4b12831b494}
\newcommand{\notehead}[2]{%
  \begin{center}\vspace*{-18pt}
  {\small\scshape Research draft for independent review\quad$\cdot$\quad\revisiondate\par}
  \vspace{5pt}
  {\color{ink}\LARGE\bfseries #1\par}
  {\large #2\par}
  \vspace{6pt}
  \begin{tabular}{@{}c@{\hspace{3.2em}}c@{}}
    {\large Magnús M. Halldórsson} & {\large Chhaya Trehan}\\[2pt]
    \href{mailto:mmh@ru.is}{\texttt{mmh@ru.is}} &
    \href{mailto:chhayat@ru.is}{\texttt{chhayat@ru.is}}\\[3pt]
    \multicolumn{2}{c}{Reykjavík University}
  \end{tabular}
  \end{center}\vspace{-5pt}%
}
\newcommand{\frontheading}[1]{%
  \par\addvspace{7pt}\noindent{\color{ink}\normalsize\bfseries #1}\par\nobreak\noindent\ignorespaces}
\allowdisplaybreaks[1]
\begin{document}
\thispagestyle{plain}

\newcommand{\shorttitle}{Entropy tensorisation from random restrictions}
\hypersetup{
  pdftitle={Entropy tensorisation from random restrictions},
  pdfauthor={Magnús M. Halldórsson and Chhaya Trehan}
}
\newcommand{\mc}{\operatorname{mc}}
\newcommand{\dd}{\mathsf{d}}
\newcommand{\Ct}{C_{\rm pin}}
\newcommand{\Co}{C_{\rm full}}
\newcommand{\Id}{\mathrm I}
\newcommand{\osc}{\operatorname{osc}}
\setcounter{tocdepth}{1}
\notehead{Entropy tensorisation from random restrictions}{One influence criterion for colourings and mutual choices}

\begingroup
\small
\setlength{\parskip}{2pt}
\setlength{\parindent}{0pt}
\pdfbookmark[1]{Abstract}{abstract}
\frontheading{Abstract}

We develop a criterion for approximate entropy tensorisation
on finite product spaces that remains effective even when
each coordinate interacts with a growing number of others.
Building on the random-block approach of Chen, Liu and
Vigoda~\cite{CLV23} and Blanca et al.~\cite{BCCPSV21},
we combine random restrictions with bounds on conditional
influences among free coordinates. In our graph-based
applications, the free vertices may form large connected
components, even in the presence of hard constraints.

Informally, entropy tensorisation allows us to bound
the relative entropy between two joint distributions
by comparing their conditional distributions one
coordinate at a time. A key algorithmic consequence
is that, for a target distribution $\mu$ on $n$
coordinates, each update of Glauber dynamics reduces
the relative entropy of the current distribution with
respect to $\mu$ by at least a $1/(Cn)$ fraction,
where $C$ is the tensorisation parameter.
When $C$ is independent of $n$, this contraction,
together with a mild additional assumption on the
conditional probabilities, implies that Glauber dynamics,
starting from any feasible initial configuration, mixes
to $\mu$ within total variation distance $\varepsilon$
in $O(n\log(n/\varepsilon))$ updates.

We apply our criterion to four sampling problems on
graphs, where each coordinate corresponds to a vertex
of a graph $G$. In each case, we obtain a tensorisation
constant $C$ that is independent of both the number
of vertices $n$ and the maximum degree $\Delta$ of $G$.

In particular, for uniform proper $q$-colourings of $G$,
we recover the entropy tensorisation and optimal mixing
time bounds of Shao and Shi~\cite{SS26v3} whenever
$q\geq\max\{\Delta+2,(1+\delta)\Delta\}$
for any fixed $\delta>0$.

For weighted proper list colourings, normalise the largest
weight in each list to one. Both bounds hold if the total
list weight at each vertex $v$ is at least
$\deg(v)+\max\{2,\delta\Delta\}$. For weighted list Potts
models with both hard and soft constraints, the same condition
suffices when each degree is replaced by the sum of incident
edge penalties and $\Delta$ by the maximum such sum.

Our fourth application concerns mutual preferences on the
complete graph. Each of $n$ people chooses one other person
or abstains. Each pair of people who choose each other
contributes a reward factor $R\ge 1$ to the weight of the
configuration. Thus a configuration with $k$ such pairs
has probability proportional to $R^k$.
For any fixed $0<\delta<1$, we obtain both bounds for
$1\le R\le n^{1-\delta}$.
We also determine the sharp asymptotic constant. For
$R=n^\gamma$ with fixed $0\le\gamma<1$, the optimal
tensorisation constant converges to
$1+\frac{\gamma}{2(1-\gamma)}$ as $n\to\infty$.

\pdfbookmark[1]{AI acknowledgement and formal verification}{ai-acknowledgment}
\frontheading{AI acknowledgement and formal verification}
With the help of OpenAI Astra, we initially developed our approach
based on random restrictions to study the mixing time of Glauber
dynamics for proper graph colourings at $q=\lceil 1.1555\Delta\rceil$.
Astra then extended the argument to $q\geq(1+\delta)\Delta$
for every fixed $\delta>0$ and all sufficiently large $\Delta$.
Its subsequent extension to weighted list colourings led to our
general criterion for approximate entropy tensorisation. Astra also
helped us identify further applications to weighted list Potts models
and mutual preferences. It developed most of the mathematical
arguments and wrote most of the manuscript and Lean code.

The authors added the introduction (Section~\ref{Sec:intro-human}),
with AI assistance, to explain the main ideas behind the proofs to
a broad audience in theoretical computer science. They are currently
reviewing the mathematical arguments in detail and revising the
exposition.

We have verified formalisations of Theorem~\ref{master} and several
of the tensorisation and mixing bounds in Lean. Verification of
Section~\ref{sec:tv}, including Lemma~\ref{pathlemma}, remains partial.

\endgroup
\smallskip
\noindent\small\textcolor{ink}{\bfseries Read first}\quad
\hyperref[sec:our-approach]{Idea, p.~\pageref*{sec:our-approach}}\quad
\hyperref[master]{Theorem, p.~\pageref*{master}}\quad
\hyperref[sec:potts]{Colourings, p.~\pageref*{sec:potts}}\quad
\hyperref[sec:model]{Choices, p.~\pageref*{sec:model}}\quad
\hyperref[sec:delete]{Deletion, p.~\pageref*{sec:delete}}\par\normalsize

\section{Introduction and Related Work}\label{Sec:intro-human}
Sampling from the joint distribution of a collection of
random variables may be computationally challenging even
when it is easy to sample each variable conditional on
the values of all the others. In this paper, we study
conditions under which we can exploit the ease of sampling
from these conditional distributions to efficiently
generate approximate samples from the joint distribution.

Let $\mu$ be the joint distribution of $n$ random
variables $X_1,\ldots,X_n$, where each $X_i$ takes
values in a finite set $\Omega_i$. We refer to an
element $x=(x_1,\ldots,x_n)$ of the product space
$\Omega=\prod_{i=1}^n \Omega_i$ as a \emph{configuration}.
The \emph{support} of $\mu$ is the set
$\operatorname{supp}(\mu)=\{x\in\Omega:\mu(x)>0\}$.
We call the configurations in this set \emph{feasible}.

A natural approach to sampling from $\mu$ is to run
\emph{Glauber dynamics}, a Markov chain on the set of
feasible configurations. The chain starts from an
arbitrary feasible configuration.
At each step, given the current configuration
$x=(x_1,\ldots,x_n)$, we choose a coordinate $i$
uniformly at random from $[n]$ and replace $x_i$ by a
value drawn from the conditional distribution
$\mu_i(\cdot\mid x_{-i})$, defined by
\[
    \mu_i(a\mid x_{-i})
    := \mu(X_i=a\mid X_{-i}=x_{-i}),
    \qquad a\in\Omega_i.
\]
Here $x_{-i}$ denotes the values of all coordinates of $x$
except coordinate $i$. We use $X_{-i}$ analogously.

Let $X^{(t)}$ denote the configuration after $t$ updates of
\GL, with $X^{(0)}$ denoting the initial configuration.
The distribution $\mu$ is stationary for \GL.
To see this, suppose that $X^{(t)}$ has distribution $\mu$.
An update at a fixed coordinate $i$ preserves the marginal
distribution of $X^{(t)}_{-i}$ and draws the new value at $i$
from its conditional distribution under $\mu$. The resulting
configuration therefore has distribution $\mu$ for every
choice of $i$, and hence also for a uniformly random choice.

Stationarity alone does not guarantee that \GL converges
to $\mu$ from every feasible initial configuration.
For this, we require that the chain be \emph{irreducible},
that is, any feasible configuration can be reached from
any other feasible configuration through a sequence of
single-coordinate updates, each occurring with positive
probability. Furthermore, since every feasible configuration
has a positive probability of remaining unchanged after an
update, the chain is \emph{aperiodic}. It follows from
the fundamental theorem of finite Markov chains
\cite[Section~1.5 and Theorem~4.9]{LP17}
that, if \GL is irreducible, then $\mu$ is its unique
stationary distribution and, for every feasible initial
configuration $x^{(0)}$,
\[
    \lim_{t\to\infty}
    \Pr\bigl(X^{(t)}=x \mid X^{(0)}=x^{(0)}\bigr)
    = \mu(x),
    \qquad \text{for every } x\in\Omega.
\]

How many updates of \GL suffice to bring the distribution
of $X^{(t)}$ within distance $\varepsilon$ of $\mu$, regardless
of the initial configuration? We measure this distance in
total variation.

\begin{definition}[Total variation distance]
\label{Def:TV-distance}
Let $\rho$ and $\mu$ be two probability distributions
on a finite set $\Omega$. The \emph{total variation
distance} between $\rho$ and $\mu$ is defined as
\[
    \|\rho-\mu\|_{\mathrm{TV}}
    := \frac{1}{2}\sum_{x\in\Omega}|\rho(x)-\mu(x)|
    = \max_{A\subseteq\Omega}|\rho(A)-\mu(A)|.
\]
\end{definition}
Observe that if $\|\rho-\mu\|_{\mathrm{TV}}\leq\varepsilon$,
then the probability of any event under $\rho$ differs
from its probability under $\mu$ by at most $\varepsilon$.
Thus, total variation distance provides a natural measure
of the quality of an approximate sample.

\begin{definition}[Mixing time {\cite[Section~4.5]{LP17}}]
\label{Def:mixing-time}
Let $P$ be the transition matrix of a finite, irreducible
and aperiodic Markov chain with state space $\mathcal X$
and stationary distribution $\mu$. For $0<\varepsilon<1$,
the \emph{mixing time} of the chain is defined as
\[
    t_{\mathrm{mix}}(\varepsilon)
    :=
    \min\left\{
        t\in\mathbb Z_{\geq 0} :
        \max_{x\in\mathcal X}
        \|P^t(x,\cdot)-\mu\|_{\mathrm{TV}}
        \leq\varepsilon
    \right\}.
\]
Here, $P^t(x,\cdot)$ denotes the distribution of the chain
after $t$ steps, starting from state $x$. By convention,
we write
$
    t_{\mathrm{mix}}:=t_{\mathrm{mix}}(1/4)
$.
\end{definition}

For \GL, $\mathcal X=\operatorname{supp}(\mu)$ and time is
measured in single-coordinate updates.

A common approach to bounding the mixing time of a reversible
Markov chain is to study its relaxation time, which is
determined by the eigenvalues of its transition matrix.

\begin{definition}[Spectral gap and relaxation time
{\cite[Section~12.2]{LP17}}]
\label{Def:relaxation-time}
Let $P$ be the transition matrix of a finite, irreducible,
aperiodic and reversible Markov chain with state space
$\mathcal X$ of size $N\geq 2$. By reversibility, the
eigenvalues of $P$ are real. Counting multiplicities,
we write them in non-increasing order as
\[
    1=\lambda_1>\lambda_2\geq\cdots\geq\lambda_N>-1.
\]
The \emph{spectral gap} of the chain is defined as
\[
    \operatorname{gap}(P):=1-\lambda_2,
\]
and its \emph{absolute spectral gap} is defined as
\[
    \operatorname{gap}_*(P)
    :=1-\max_{2\leq i\leq N}|\lambda_i|.
\]
The \emph{relaxation time} of the chain is defined as
the reciprocal of its absolute spectral gap, that is,
\[
    t_{\mathrm{rel}}
    :=\frac{1}{\operatorname{gap}_*(P)}.
\]
\end{definition}
As we show in Appendix~\ref{App:GL}, \GL is reversible with
respect to $\mu$ and its transition matrix has non-negative
eigenvalues. The two spectral gaps therefore coincide. When the
chain is irreducible and has at least two states, we obtain
\[
    t_{\mathrm{rel}}
    = \frac{1}{\operatorname{gap}(P)}
    = \frac{1}{1-\lambda_2}.
\]

The mixing time of a reversible Markov chain can be
bounded in terms of its relaxation time and the smallest
probability assigned to a state by its stationary
distribution. In particular, letting
$\mu_{\min}=\min_{x\in\mathcal X}\mu(x)$, it follows
from Levin and Peres~\cite[Theorem~12.4]{LP17} that
\begin{equation}
\label{eq:relaxation-mixing}
    t_{\mathrm{mix}}(\varepsilon)
    \leq t_{\mathrm{rel}}
    \log\left(\frac{1}{\varepsilon\mu_{\min}}\right).
\end{equation}

In many sampling problems the number of feasible configurations
is exponential in $n$. For example, if $\mu$ is uniform on
$|\mathcal X|=2^{\Theta(n)}$ states, then
$\log(1/\mu_{\min})=\Theta(n)$. Even if $t_{\mathrm{rel}}=O(n)$,
inequality~\eqref{eq:relaxation-mixing} gives only the bound
\[
    O\left(n^2+n\log(1/\varepsilon)\right).
\]
To obtain a sharper bound, we study how quickly the relative
entropy of the distribution of the chain with respect to $\mu$
decreases. We will see how entropy contraction can reduce the
dependence on $\mu_{\min}$ from $\log(1/\mu_{\min})$ to
$\log\log(1/\mu_{\min})$.

\begin{definition}[Relative entropy]
\label{Def:relative-entropy}
Let $\rho$ and $\mu$ be two probability distributions
on a finite set $\mathcal X$ such that
$\operatorname{supp}(\rho)\subseteq\operatorname{supp}(\mu)$.
The \emph{relative entropy}, also known as the
\emph{Kullback--Leibler (KL) divergence}, of $\rho$
with respect to $\mu$ is defined as
\[
    D_{\mathrm{KL}}(\rho\Vert\mu)
    :=
    \sum_{x\in\operatorname{supp}(\rho)}
    \rho(x)\log\frac{\rho(x)}{\mu(x)}.
\]
\end{definition}
Throughout this paper, $\log$ denotes the natural
logarithm, unless stated otherwise.

Pinsker's inequality connects relative entropy to the total
variation distance used to define mixing time
(Definition~\ref{Def:mixing-time}).

\begin{definition}[Pinsker's inequality~{\cite[Lemma~2]{Can22}}]
\label{def:pinsker}
For $\rho$ and $\mu$ as in Definition~\ref{Def:relative-entropy},
\begin{equation}
\label{eq:pinsker}
    \|\rho-\mu\|_{\mathrm{TV}}
    \leq
    \sqrt{\frac{1}{2}D_{\mathrm{KL}}(\rho\Vert\mu)}.
\end{equation}
\end{definition}

Let $\rho_t$ denote the distribution of $X^{(t)}$ when
\GL starts from a feasible configuration $x^{(0)}$.
By~\eqref{eq:pinsker}, to prove $t_{\mathrm{mix}}(\varepsilon)\leq t$,
it suffices to show that
$D_{\mathrm{KL}}(\rho_t\Vert\mu)\leq 2\varepsilon^2$
for every such starting configuration.

\paragraph{Bounding the initial relative entropy.}

Since $\rho_0$ assigns probability one to $x^{(0)}$, we have
\begin{equation}
\label{eq:initial-relative-entropy}
    D_{\mathrm{KL}}(\rho_0\Vert\mu)
    = \log\frac{1}{\mu(x^{(0)})}
    \leq \log\frac{1}{\mu_{\min}}.
\end{equation}

\paragraph{From entropy contraction to mixing time.}

Suppose that there exists a constant $C\geq 1$,
independent of $n$, such that each update of \GL
reduces the relative entropy by at least a $1/(Cn)$
fraction. In other words, for every $t\geq 0$,
\begin{equation}
\label{eq:entropy-contraction}
    D_{\mathrm{KL}}(\rho_{t+1}\Vert\mu)
    \leq
    \left(1-\frac{1}{Cn}\right)
    D_{\mathrm{KL}}(\rho_t\Vert\mu).
\end{equation}
Iterating~\eqref{eq:entropy-contraction} and
using~\eqref{eq:initial-relative-entropy}, we obtain
\begin{align*}
    D_{\mathrm{KL}}(\rho_t\Vert\mu)
    &\leq
    \left(1-\frac{1}{Cn}\right)^t
    D_{\mathrm{KL}}(\rho_0\Vert\mu)
    \leq
    \exp\left(-\frac{t}{Cn}\right)
    \log\frac{1}{\mu_{\min}}.
\end{align*}

By~\eqref{eq:pinsker}, it suffices to make this upper bound
at most $2\varepsilon^2$. Solving for $t$ gives, for
$0<\varepsilon\leq 1/2$ and $|\mathcal X|\geq 2$,
\begin{equation}
\label{eq:entropy-mixing}
    t_{\mathrm{mix}}(\varepsilon)
    \leq
    \left\lceil
    Cn\left(
        \log\log\frac{1}{\mu_{\min}}
        +\log\frac{1}{2\varepsilon^2}
    \right)
    \right\rceil.
\end{equation}

For the uniform distribution on $2^{\Theta(n)}$ states,
\eqref{eq:entropy-mixing} yields
$t_{\mathrm{mix}}(\varepsilon)=O\bigl(n\log(n/\varepsilon)\bigr)$.
For fixed $\varepsilon$, the bound improves from
$O(n^2)$ in~\eqref{eq:relaxation-mixing} with
$t_{\mathrm{rel}}=O(n)$ to $O(n\log n)$.

This leads us to the following question.

\begin{quote}
\emph{Under what conditions on the target distribution
$\mu$ does \GL satisfy the entropy contraction inequality
\eqref{eq:entropy-contraction}?}
\end{quote}

\input{RelatedWork}

\section{The general criterion}
\label{sec:criterion}

Section~\ref{sec:our-approach} reduced the problem to two bounds
on $\E_U[D_U]$. Block factorisation gives the lower bound.
For the upper bound, we must compare the decrease in relative
entropy from updating all of $U$ with the decreases from updating
its coordinates one at a time. Theorem~\ref{master} gives
sufficient conditions for this comparison.

First fix the set $U$ of free coordinates and a feasible pinning
$\tau$ of the coordinates outside $U$. Write $\mu^\tau$ for the
conditional distribution of $X_U$ given this pinning. Partition
$U$ into non-empty, pairwise disjoint blocks $B_1,\ldots,B_r$ and
write $Y_i=X_{B_i}$ for the vector of values in block $B_i$.

For a graph colouring, the connected components of the graph
induced by $U$ give one such partition. The colours in distinct
components are independent under $\mu^\tau$, so we can apply
entropy tensorisation for product distributions across the
components~\cite[Lemma~4.1]{CLV23}. The blocks in
Figure~\ref{fig:rr-weak}, however, can still influence one another.
How do we account for this dependence?

\subsection{The entropy comparison matrix}
\label{sec:matrix-motivation}

Let $\nu$ be any distribution on the free coordinates with
$\operatorname{supp}(\nu)\subseteq\operatorname{supp}(\mu^\tau)$,
and write $D=D_{\mathrm{KL}}(\nu\Vert\mu^\tau)$. We compare two
ways of revealing a block. Throughout this subsection, a subscript
$B_i$ denotes the distribution of $Y_i$, and a subscript $<i$
denotes the distribution of $Y_{<i}=(Y_1,\ldots,Y_{i-1})$.

\paragraph{Revealing the blocks in order.}
Reveal $B_1,\ldots,B_r$ in turn. By the chain rule~\eqref{eq:chain-rule},
the contribution of $B_i$ to $D$ is
\begin{equation}\label{eq:block-contribution}
 A_i:=\E_{y_{<i}\sim\nu_{<i}}\!
 \left[D_{\mathrm{KL}}\bigl(
 \nu_{B_i}(\cdot\mid y_{<i})\Vert
 \mu^\tau_{B_i}(\cdot\mid y_{<i})\bigr)\right].
\end{equation}
The first contribution is simply the marginal relative entropy
$A_1=D_{\mathrm{KL}}(\nu_{B_1}\Vert\mu^\tau_{B_1})$. The chain
rule gives
\begin{equation}\label{eq:block-chain-rule}
 D=\sum_{i=1}^r A_i.
\end{equation}

\paragraph{Revealing a given block last.}
Write $Y_{-i}=(Y_j)_{j\ne i}$ for the values of all other blocks
and $\nu_{-B_i}$ for their joint distribution under $\nu$.
If we reveal $B_i$ last, its contribution is
\begin{equation}\label{eq:block-conditional-entropy}
 E_i:=\E_{y_{-i}\sim\nu_{-B_i}}\!
 \left[D_{\mathrm{KL}}\bigl(
 \nu_{B_i}(\cdot\mid y_{-i})\Vert
 \mu^\tau_{B_i}(\cdot\mid y_{-i})\bigr)\right].
\end{equation}
This is exactly the decrease in $D$ when we update $B_i$.
\begin{center}
\begin{tabular}{c|ccc}
\multicolumn{4}{c}{Blocks revealed before $B_i$ in Figure~\ref{fig:rr-weak}}\\[3pt]
 & $B_1$ & $B_2$ & $B_3$ \\ \hline
 In $A_i$ & None & $B_1$ & $B_1,B_2$ \\
 In $E_i$ & $B_2,B_3$ & $B_1,B_3$ & $B_1,B_2$
\end{tabular}
\end{center}
For instance, $A_2$ conditions only on $B_1$, whereas $E_2$
conditions on both $B_1$ and $B_3$. The last block has $A_3=E_3$.

\paragraph{Why a matrix?}
Our goal is approximate entropy tensorisation across blocks,
\begin{equation}\label{eq:block-at}
 D\leq C\sum_{j=1}^r E_j.
\end{equation}
If the blocks are independent under $\mu^\tau$, convexity of
relative entropy gives $A_i\leq E_i$ for each $i$. For dependent
blocks, the bound on $A_i$ may also involve the other $E_j$.
We therefore seek a non-negative \emph{entropy comparison matrix}
$\Gamma$ such that, for every admissible $\nu$,
\begin{equation}\label{eq:entropy-comparison}
 A_i\leq\sum_{j=1}^r\Gamma_{ij}E_j,\qquad i\in[r].
\end{equation}
Row $i$ bounds the contribution of $B_i$ in the chosen order.
For example, $\Gamma_{23}$ is the coefficient of $E_3$ in the
bound on $A_2$. We construct $\Gamma$ from the conditional
probabilities under $\mu^\tau$, independently of $\nu$.

\paragraph{Why column sums?}
Adding the rows of~\eqref{eq:entropy-comparison} and collecting
the terms multiplying each $E_j$ gives
\begin{equation}\label{eq:column-sum-comparison}
 D=\sum_i A_i
 \leq\sum_j\Bigl(\sum_i\Gamma_{ij}\Bigr)E_j
 \leq\Bigl(\max_j\sum_i\Gamma_{ij}\Bigr)\sum_j E_j.
\end{equation}
Thus the largest column sum is a valid $C$ in~\eqref{eq:block-at}.
For independent blocks we can take $\Gamma=\Id_r$ and $C=1$.
To pass from blocks to individual coordinates, we will also
bound $E_j$ within each block.

\paragraph{When the value of a block matters.}
For colourings and Potts models, one column per block suffices.
For mutual preferences, suppose that person $j$ chooses $k$.
Only $k$ can reciprocate. Taking the worst possible choice by
$j$ separately for each other person would count this incentive
many times.

We therefore partition the possible values of $Y_j$ into groups
indexed by $d$. Write $E_j=\sum_d\ell_{jd}$, where $\ell_{jd}\geq0$
is the contribution of group $d$ to $E_j$
(Section~\ref{sec:local}). We give each group its own column and
seek the refined comparison
\begin{equation}\label{eq:refined-comparison}
 A_i\leq\sum_{j,d}\Gamma_{i;jd}\ell_{jd}.
\end{equation}
As in~\eqref{eq:column-sum-comparison}, we first sum over the
rows for a fixed group $d$ and only then maximise over the groups
of $B_j$. This gives
\[
 D\leq\sum_{j,d}\Bigl(\sum_i\Gamma_{i;jd}\Bigr)\ell_{jd}
 \leq\sum_j\Bigl(\max_d\sum_i\Gamma_{i;jd}\Bigr)E_j.
\]
With one group per block we recover~\eqref{eq:entropy-comparison}.

\subsection{How revealing one block affects another}
\label{sec:test}

We now construct $\Gamma$ for a fixed collection of blocks.
Here $i$ and $j$ index blocks. We ask how revealing $Y_j=b$
changes the probability that $Y_i=a$, allowing for dependence
through blocks whose values are still unknown.

Suppose we have revealed the blocks in $F\subseteq[r]$ and
$i\notin F$. For feasible values $y_F$, write
$\pi_i^F(a)=\mu^\tau(Y_i=a\mid Y_F=y_F)$. The following bounds
must hold for every such $F$ and $y_F$.

\paragraph{Grouping possible values.}
Fix a partition of the possible values of each $Y_i$ into
groups, called \emph{cells}. For each $F$, mark some cells
of $B_i$ as \emph{active} and combine the remaining values into
one \emph{residual group}. The choice of active cells may depend
on which blocks we have revealed, but must be independent of
their values. For colourings we can use one active cell per block.
For mutual preferences we can use a separate active cell for
each possible partner who is still free. Let $\mathcal I$ contain
the pairs $c=(i,Q)$ for which cell $Q$ of $B_i$ is active for
at least one $F$.

\paragraph{Revealing the other blocks.}
For each active cell of $B_i$ and for its residual group,
choose an order in which to reveal the blocks outside
$F\cup\{i\}$. The order may depend on $i$, the group and $F$,
but must be independent of the revealed values.
Immediately before revealing $B_j$, let $J$ consist of $F$
and the blocks already revealed in this order.

Fix a value $a$ in the group under consideration. Before seeing
$Y_j$, choose a number $c_{ja}$ using only information already
revealed. For each $b$ with $\pi_j^J(b)>0$, put
\[
 \Delta_{a;jb}
 :=\bigl|\pi_i^J(a\mid Y_j=b)-c_{ja}\bigr|.
\]
Taking $c_{ja}=\pi_i^J(a)$ measures the change from the current
probability. For mutual preferences we can instead compare with
the probability given that $j$ abstains. Set $\Delta_{a;jb}=0$
when $\pi_j^J(b)=0$. For feasible $b$ in a cell of $B_j$ that
is inactive at $J$, we require the difference to vanish.
If $\pi_i^F(a)=0$, choose $c_{ja}=0$ so that all differences for $a$ vanish.

\paragraph{Two bounds on these changes.}
First fix $a$ and average over the possible values $b$ at each
step. Choose $w\geq0$ so that for every feasible sequence of revealed values,
\begin{equation}\label{rowtest}
 \sum_{j,b}\pi_j^J(b)\Delta_{a;jb}\leq w\,\pi_i^F(a).
\end{equation}
Here $J$ changes with $j$. The bound compares the sum of the
changes along the order with the probability of $a$ at the start.

Next fix the revealed value $b$ and sum over the possible
values $a$ in a group of $B_i$. Let $L$ be a non-negative matrix
indexed by $\mathcal I$ in both dimensions. Let $H$ have non-negative
entries, one row per block and one column per index in $\mathcal I$.
For every cell $d=(j,Q')$ active at $J$ and every $b\in Q'$, require
\begin{equation}\label{coltest}
 \sum_{a\in Q}\Delta_{a;jb}\leq L_{cd}
 \quad\bigl(c=(i,Q)\text{ active at }F\bigr),
 \qquad
 \sum_{a\,\mathrm{residual}}\Delta_{a;jb}\leq H_{id}.
\end{equation}
Each sum uses its own group's order and the same $b$ throughout.
The entries of $L$ and $H$ must work for all $F$ and all feasible
revealed values.

\paragraph{Constructing the comparison matrix.}
Let $P_i(y,a)=\mu^\tau(Y_i=a\mid Y_{-i}=y_{-i})$.
We require $P_i(y,a)\leq K\pi_i^F(a)$ for every feasible
$y_{-i}$ extending $y_F$. This bounds the factor by which revealing
all the other blocks can increase the probability of $a$.

Let $(J_0)_{ic}$ be $1$ if cell $c$ belongs to $B_i$ and $0$
otherwise. Thus $J_0L$ adds the rows of $L$ belonging to the
same block, and $H$ accounts for the residual group.
Choose $s>0$ and set
\begin{equation}\label{matrix}
 c_0=2+16w,\quad T=c_0L,\quad U_0=c_0(J_0L+H),\quad
 \Lambda(s,K)=\frac{(1+s)(1+2s)}{s}K^s.
\end{equation}
Require the spectral radius of $2T$ to be less than $1$.
Then $(\Id-2T)^{-1}=\sum_{k\geq0}(2T)^k$ accounts for
successive influences through other blocks. Define
\begin{equation}\label{Gformula}
 \Gamma_{i;jd}=(1+1/s)\1_{\{i=j\}}+
 2\Lambda(s,K)\left[U_0(\Id-2T)^{-1}\right]_{id}.
\end{equation}
For $B_j$ we include one column for each $d=(j,Q')\in\mathcal I$
and one extra column for all values that are never active.
In this extra column, called the dummy column, the second term
is zero. A cell active for some $F$ keeps its own column even
when it is inactive at another step.

Proposition~\ref{localbound} proves~\eqref{eq:refined-comparison}
with this $\Gamma$. Any entrywise upper bound on $\Gamma$ also
suffices. The parameters may vary with the collection of blocks.
In particular, $K$ may grow with $n$ if the resulting column
bounds remain small enough.

\subsection{Which collections of blocks do we test?}
\label{sec:which}

We now return to the random choice of $U$. Fix an initial feasible
pinning $\tau$ and let $V'$ be the coordinates it leaves free.
Choose $U\subseteq V'$ independently of the configuration and
of the distribution $\nu$ being compared with $\mu^\tau$.
Pin the coordinates in $V'\setminus U$.

For each $U$, partition the free coordinates in $U$ into a
regular set $T_0$ and an exceptional set $B_0$. Partition $T_0$
further into regular blocks of size at most $m$. Both partitions
must be determined by $\mu^\tau$ and $U$ alone. We apply
Section~\ref{sec:test} to two types of collections, fixing all
coordinates outside the collection in each case.
\begin{enumerate}
 \item \emph{Regular blocks.} Pin all exceptional coordinates.
 The matrix $\Gamma^0$ for the regular blocks bounds the decrease
 in relative entropy when we update $T_0$ jointly.
 \item \emph{One exceptional coordinate at a time.} For each
 $i\in B_0$, leave $i$ free along with $T_0$ and pin all other
 exceptional coordinates. Add the singleton block $\{i\}$ to
 the regular blocks. We use just the row of $\Gamma^i$ for
 $\{i\}$ to bound the contribution of $i$ after the update.
\end{enumerate}

\paragraph{Within each block.}
For a regular block of size at least $2$, fix the coordinates
outside it. After every further feasible pinning inside the block,
require that each full conditional probability at a free coordinate
is at most $K_0$ times its marginal probability, and that any two
distinct free coordinates have maximal correlation at most $r_0<1$.
Here a full conditional probability conditions on all other free
coordinates. Maximal correlation is the largest absolute correlation
between functions of the two coordinates with positive variances.
We take it to be $0$ if either coordinate is constant.
By Section~\ref{small}, the tensorisation constant within a block
is at most $C_0=m\bigl(2+K_0^2(2/(1-r_0))^{m-1}\bigr)$.
If every block is a singleton, take $C_0=1$.

\paragraph{The two coefficients of $e_j$.}
Recall from Section~\ref{sec:our-approach} that $g_j(U)$ is the
weight multiplying $e_j$ in the bound
$D_{T_0}\leq\sum_{j\in U}g_j(U)e_j$.
Here $D_{T_0}$ is the relative entropy removed by resampling all
regular coordinates together. We use $b_j(U)$ to weight $e_j$
when bounding the sum of the conditional relative entropies at
exceptional coordinates after this update. In both bounds, $e_j$
refers to the distribution before the update.

For $j\in U$, let $D(j)$ be its regular block or $\{j\}$ if $j$
is exceptional. The supremum is over feasible values $x$ outside
the collection, and the maximum is over all columns $d$ for $D(j)$,
including the dummy column. We define
\begin{align}
 g_j(U)&:=C_0\1_{\{j\in T_0\}}\sup_x\max_d
           \sum_{C\text{ regular}}\Gamma^0_{C;D(j)d},\label{good}\\
 b_j(U)&:=C_0\sum_{\substack{i\in B_0\\j\in T_0\cup\{i\}}}
           \sup_x\max_d\Gamma^i_{\{i\};D(j)d}.\label{bad}
\end{align}
Both weights vanish outside $U$. For regular $j$, equation~\eqref{good}
uses the largest column sum for its block, multiplied by $C_0$.
For exceptional $j$, $g_j(U)=0$. In~\eqref{bad}, a regular coordinate
can contribute to several exceptional coordinates. We interpret
absent entries as zero.

\begin{theorem}[Random restrictions and conditional influences]\label{master}
Let $\mu$ be a distribution on a product of $n$ finite sets.
After every feasible pinning $\tau$, including the empty pinning,
let $V'$ be the set of free coordinates. Suppose we can choose
$U\subseteq V'$ as in Section~\ref{sec:which} so that the following
conditions hold with common constants $0<\theta\leq1$,
$B_*<\infty$ and $0\leq\gamma<1$.
\begin{enumerate}
 \item \emph{Block factorisation.}
 For every distribution $\nu$ on the free coordinates with
 $\operatorname{supp}(\nu)\subseteq\operatorname{supp}(\mu^\tau)$,
 write $D=D_{\mathrm{KL}}(\nu\Vert\mu^\tau)$ and $-U=V'\setminus U$.
 As in Definition~\ref{def:rr-conditional-kl}, require
 \begin{equation}\label{retainhyp}
 D_U:=\E_{x_{-U}\sim\nu_{-U}}\!
 \left[D_{\mathrm{KL}}\bigl(
 \nu_U(\cdot\mid x_{-U})\Vert
 \mu^\tau_U(\cdot\mid x_{-U})\bigr)\right],
 \qquad \E_U[D_U]\geq\theta D.
 \end{equation}
 \item \emph{Bounds on conditional influences.}
 The tests in Sections~\ref{sec:test} and~\ref{sec:which} hold
 and, for every $j\in V'$,
 \begin{equation}\label{columnbudget}
 \E_U[g_j(U)]\leq B_*,
 \qquad \E_U[b_j(U)]\leq\gamma\theta.
 \end{equation}
\end{enumerate}
Then approximate entropy tensorisation holds after every feasible
pinning. For every such $\nu$, with $e_i=D_{\{i\}}$,
\[
 \boxed{D\leq C\sum_{i\in V'}e_i,\qquad
 C=\max\left\{1,\frac{B_*}{(1-\gamma)\theta}\right\}.}
\]
Suppose also that, after every feasible pinning, each full
conditional probability at a free coordinate is at most $K_*$
times its marginal probability, with $\log K_*\leq c n^d$ for
fixed $c,d\geq0$. Then, from any feasible initial configuration,
\GL mixes to $\mu$ within total variation distance $\varepsilon$
in
\[
 t_{\mathrm{mix}}(\varepsilon)
 =O_{C,c,d}\bigl(n\log(n/\varepsilon)\bigr)
 \qquad(0<\varepsilon\leq1/2)
\]
updates, each resampling one uniformly chosen coordinate.
For a pinned distribution the same bound holds with the number
of free coordinates in place of $n$ if the growth condition
holds with that number.
\end{theorem}

\paragraph{Applying Theorem~\ref{master}.}
In all four applications, we include each coordinate of $V'$
in $U$ independently with probability $p\in(0,1)$.
Uniform entropic independence~\eqref{eq:ei} gives
$\theta=p^A$ by Section~\ref{retained}. We take $\gamma=1/2$,
so $C=\max\{1,2B_*p^{-A}\}$. The theorem also allows dependent
choices of the coordinates in $U$ whenever both conditions hold.

The bounds in~\eqref{columnbudget} apply to each coordinate
separately. They allow many exceptional coordinates, provided
their total expected contribution to each $b_j$ is small enough.
When every block is a singleton and there are no exceptions,
$b_j(U)=0$ and a uniform bound on the column sums of $\Gamma$
suffices for~\eqref{columnbudget}.

\section{Proof of the local comparison}\label{sec:local}
Fix a collection of blocks as in Section~\ref{sec:test}.
We keep the notation of Section~\ref{sec:matrix-motivation}.
Under the feasible pinning $\tau$, the reference distribution is
$\mu^\tau$. Let $\nu$ be any distribution with
$\operatorname{supp}(\nu)\subseteq\operatorname{supp}(\mu^\tau)$.
Here $i$ indexes a block $B_i$ and $Y_i=X_{B_i}$. Define
\[
 \dd(u,v)=u\log(u/v)-u+v,\qquad h(u,v)=(\sqrt u-\sqrt v)^2.
\]
Use continuity at $u=0$ and set $\dd(u,0)=+\infty$ for $u>0$ and $\dd(0,0)=0$. The sum of $\dd$ over all possible values is relative entropy. Also $h\le\dd$, by $z\log z-z+1\ge0$ applied at $z=\sqrt{u/v}$. Denote the expected conditional relative entropy of block $B_i$ by $E_i$, with contributions
\[
 e_{ia}=\E_\nu\dd(\nu_{B_i}(a\mid Y_{-i}),P_i(Y,a)),\qquad E_i=\sum_a e_{ia}.
\]
Fix $F\subseteq[r]\setminus\{i\}$ and let $\nu_F$ denote the distribution of $Y_F$ under $\nu$. For each $y_F$ with $\nu_F(y_F)>0$,
write $\nu^F$ for the distribution under $\nu$ given $Y_F=y_F$ and
$\nu_i^F(a)$ for the conditional probability of $Y_i=a$. As in Section~\ref{sec:test},
$\pi_i^F(a)$ is the corresponding probability under $\mu^\tau$ given the same $y_F$.
After resampling $B_i$ with the other blocks fixed, the conditional
marginal at $B_i$ is $q_i^F(a)=\E_{\nu^F}P_i(Y,a)$. Joint convexity gives
\begin{equation}\label{dp}
 \E_{\nu_F}\dd(\nu_i^F(a),q_i^F(a))\le e_{ia}.
\end{equation}
\begin{lemma}[A scalar comparison]\label{lem:scalar}
For $s>0$, $K\ge1$, and $q\le Kv$ we have
\begin{equation}\label{scalar}
 \dd(u,v)\le(1+1/s)\dd(u,q)+\Lambda(s,K)h(q,v),
 \qquad \Lambda(s,K)=\frac{(1+s)(1+2s)}s K^s.
\end{equation}
\end{lemma}
\begin{proof}
The inequality $u z\le\dd(u,q)+q(\exp z-1)$ follows by maximising over $u$. Use $z=s\log(q/v)$ and expand the terms. The remainder after $(1+1/s)\dd(u,q)$ is at most
\[
 \frac{v}{s}\left[y^{2+2s}-1-(1+s)(y^2-1)\right],\qquad y=\sqrt{q/v}.
\]
The bracket and its first derivative vanish at one. On $[0,\sqrt K]$ its second derivative is at most $2(1+s)(1+2s)K^s$. Taylor's formula gives the result. The zero cases follow by limits or directly.
\end{proof}

\paragraph{Tracking the error in a group of values.}
For each active index $c=(i,Q)$ put
\[
 m_c=\max_{F:\,c\ {\rm active}}\E_{\nu_F}
 \sum_{a\in Q}h(\nu_i^F(a),\pi_i^F(a)),
 \qquad \ell_c=\sum_{a\in Q} e_{ia}.
\]
The maximum is over sets, after averaging their values. Also put $r_{ia}(F)=\E_{\nu_F}h(q_i^F(a),\pi_i^F(a))$.

\begin{lemma}[Conditional probability comparison]\label{lem:response}
For each $F$ we have
\begin{equation}\label{transfer}
 \sum_{a\in Q}r_{ia}(F)\le (Tm)_c \quad(c\text{ active at }F),
 \qquad \sum_a r_{ia}(F)\le (U_0m)_i.
\end{equation}
\end{lemma}
\begin{proof}
Fix the values of $Y_F$. Reveal the other blocks in the order
chosen for the group containing $a$. Under $\mu^\tau$, the
conditional probability of $Y_i=a$ starts at $\pi_i^F(a)$ and
ends at $P_i(Y,a)$. Sum the successive changes and average
under $\nu^F$. Since $\sum_b(\nu_j^J(b)-\pi_j^J(b))=0$, we can
subtract $c_{ja}$ at each step to obtain
\[
 q_i^F(a)-\pi_i^F(a)=
 \sum_{j,b}\E_{\nu^F}
 \left[(\nu_j^J(b)-\pi_j^J(b))
       (\pi_i^J(a\mid Y_j=b)-c_{ja})\right].
\]
Let $d_a$ be the absolute value of this difference and set
\[
 W_a=\sum_{j,b}\E_{\nu^F}
   \big[\Delta_{a;jb}\,h(\nu_j^J(b),\pi_j^J(b))\big].
\]
Using $|u-v|\le2\sqrt{v h(u,v)}+h(u,v)$ and Cauchy--Schwarz across both the inputs and the prefixes, \eqref{rowtest} gives
\[
 d_a\le 2\sqrt{w\pi_i^F(a)W_a}+W_a .
\]
For $\pi_i^F(a)>0$ the squared difference of the two square roots is at most $\min(d_a,d_a^2/\pi_i^F(a))$. Use the first bound for $d_a\le2W_a$, and otherwise use $d_a\le4\sqrt{w\pi_i^F(a)W_a}$ in the second. The result is at most $c_0W_a$. When $\pi_i^F(a)=0$, both probabilities vanish.

Sum $W_a$ over the group before maximising anything. The input probabilities at a given step are the same throughout this sum. By \eqref{coltest}, the sum of the absolute changes at a given $b$ is bounded by the entry of $L$ or $H$ for its input cell. We can therefore sum the input discrepancies over that cell. For each $j$ the set $J$ is fixed by the indices. After averaging over $Y_F$ the resulting expected sum of input discrepancies is at most $m_d$. This proves both bounds, including the residual group. The same argument holds if the telescope stops at a prefix length fixed independently of the values, with the final probability replaced by the reference conditional marginal at the stopping set and the sum restricted to the preceding inputs.
\end{proof}

\begin{proposition}\label{localbound}
Write $\ell_{jd}$ for the cell costs $\ell_c$ at $j$, assigning to the dummy index the sum of costs of values that never belong to an active cell. Then $\sum_d \ell_{jd}=E_j$. For any predetermined $F$ excluding block $i$,
\[
 \E_{\nu_F}\KL{\nu_i^F}{\pi_i^F}\le\sum_{j,d}\Gamma_{i;jd} \ell_{jd} .
\]
In particular $\KL{\nu}{\mu^\tau}\le\sum_j(\max_d\sum_i \Gamma_{i;jd})E_j$.
\end{proposition}
\begin{proof}
Insert $\sqrt{q_i^F(a)}$ between the two square roots in $m_c$. Bound the squared difference by twice the sum of the resulting squares. By $h\le\dd$, \eqref{dp} and \eqref{transfer},
\[
 m\le2\ell+2Tm,\qquad m\le2(\Id-2T)^{-1}\ell
\]
entrywise, since the inverse is a convergent series of non-negative matrices. Apply \eqref{scalar} to each $(\nu_i^F(a),q_i^F(a),\pi_i^F(a))$ and average. The first term costs at most $(1+1/s)E_i$, the remainder at most $\Lambda(s,K)(U_0m)_i$. The sum of the $\ell_c$ for one input block is at most $E_j$, giving \eqref{Gformula}. The joint bound follows by the chain rule~\eqref{eq:chain-rule} in any fixed order.
\end{proof}

\paragraph{A refinement used for sharp constants.}
When applying the chain rule~\eqref{eq:chain-rule} in a random order, let $F_i$ be the indices of the blocks revealed before $B_i$ and allow $s_{ia},K_{ia}$ in \eqref{scalar} to depend on the indices $i,a,F_i$ only. The same proof before summing over the values of $Y_i$ gives
\begin{equation}\label{mainbound}
 \KL{\nu}{\mu^\tau}\le \sum_{i,a}(1+\E_{\rm ord}[1/s_{ia}])e_{ia}
 +\E_{\rm ord}\sum_{i,a}\Lambda(s_{ia},K_{ia})r_{ia}(F_i).
\end{equation}

\section{From random restrictions to single-coordinate updates}\label{sec:global}
\subsection{A uniform estimate on a fixed number of coordinates}\label{small}
Fix the coordinates outside a regular block of size at least $2$.
Let $\tau$ be any feasible pinning that fixes these values and
possibly some coordinates inside the block. Write $\mu^\tau$
for the distribution on the free coordinates and let $\nu$ be
any distribution supported on $\operatorname{supp}(\mu^\tau)$.
In this subsection we write $r,K$ for $r_0,K_0$. The argument
applies to any distribution satisfying these two bounds under
all further feasible pinnings.

\paragraph{Variance and connectivity.}
If $k\geq1$ coordinates are free, we first prove
\begin{equation}\label{smallgap}
 \Var_{\mu^\tau} f\le B_k\sum_i\E_{\mu^\tau}\Var_{\mu^\tau}(f\mid X_{-i}),
 \qquad B_k=\left(\frac{2}{1-r}\right)^{k-1}.
\end{equation}
This is immediate for $k=1$. Take $f$ centred. For any two distinct free coordinates $i,j$, let $F_i=\E_{\mu^\tau}[f\mid X_i]$ and define $F_j$ similarly. With $H=\E_{\mu^\tau} F_i^2+\E_{\mu^\tau} F_j^2$, the bound on maximal correlation gives
\[
 H=\E_{\mu^\tau}[f(F_i+F_j)]\le \sqrt{\Var_{\mu^\tau}(f)\,(1+r)H}.
\]
Thus $(1-r)\Var_{\mu^\tau} f\le \E_{\mu^\tau}\Var_{\mu^\tau}(f\mid X_i)+\E_{\mu^\tau}\Var_{\mu^\tau}(f\mid X_j)$. Apply induction under the two pinnings and average. Each local variance is counted at most twice. This proves \eqref{smallgap}. Thus any two feasible configurations under $\mu^\tau$ can be joined by changing one coordinate at a time. Otherwise the indicator of a connected component would have positive variance and all its conditional variances would vanish.

\paragraph{From variance to a finite entropy constant.}
Put $f=\nu/\mu^\tau$ on the support. By Cauchy--Schwarz applied to $(\sqrt f-1)(\sqrt f+1)$,
\[
 \|\nu-\mu^\tau\|_{\TV}^2\le 1-(\E_{\mu^\tau}\sqrt f)^2=\Var_{\mu^\tau}\sqrt f\le B_k\sum_i e_i .
\]
For the last inequality apply \eqref{smallgap} to $\sqrt f$. The expected local variance is at most the local cost, since for two probability vectors $u,v$,
$1-(\sum_z\sqrt{u(z)v(z)})^2\le\KL{u}{v}$ by Jensen and $1-t\le-\log t$. For fixed $x_{-i}$, the corresponding factor in the variance bound is $\nu_{-i}(x_{-i})/\mu^\tau_{-i}(x_{-i})$.

Write $q_i=(\nu P_i)_i$ for the marginal after updating coordinate $i$. Data processing gives $\KL{\nu_i}{q_i}\le\KL{\nu}{\nu P_i}=e_i$. Testing the entropy variational inequality for $\nu_i,q_i$ at $\log(q_i/\mu^\tau_i)$ gives
\[
 M_i\le 2e_i+\log\sum_z q_i(z)^2/\mu^\tau_i(z)
 \le 2e_i+\sum_z (q_i(z)-\mu^\tau_i(z))^2/\mu^\tau_i(z).
\]
Ratios are taken on the appropriate supports. By the conditional probability bound,
$|q_i(z)-\mu^\tau_i(z)|\le K\mu^\tau_i(z)\|\nu-\mu^\tau\|_{\TV}$.
Thus $M_i\le (2+K^2 B_k)\sum_j e_j$. Reveal the coordinates in a fixed order and apply this estimate conditional on each prefix. Each remaining conditional cost averages back to the original one. The chain rule~\eqref{eq:chain-rule} therefore gives, for any $k\le m$,
\begin{equation}\label{smallat}
 D\le C_m\sum_i e_i,\qquad C_m=m(2+K^2 B_m).
\end{equation}
This is finite for every $m$, but grows with $m$. The induction below uses it only on blocks of fixed size.

\subsection{How much relative entropy remains on the free coordinates?}\label{retained}
Fix a feasible pinning $\tau$ and let $V'$ be the set of free coordinates.
Include each coordinate of $V'$ in $U$ independently with probability $p$,
and pin the coordinates in $V'\setminus U$.
For any admissible $\nu$, let $F(p)=\E_U[D_U]$, where $D_U$ is
defined in~\eqref{retainhyp}. Differentiating the finite sum over $U$ gives
\[
 pF'(p)=\E_U\sum_{i\in U}(D_U-D_{U\setminus\{i\}})\le AF(p).
\]
By the chain rule~\eqref{eq:chain-rule}, the difference
$D_U-D_{U\setminus\{i\}}$ is the marginal relative entropy at $i$
after conditioning on $X_{-U}$, averaged over $X_{-U}\sim\nu_{-U}$.
Applying~\eqref{eq:ei} under each such pinning gives the inequality.
Thus $F(p)/p^A$ is non-increasing for $p>0$. Since $F(1)=D$, we have
\begin{equation}\label{potts:retain}
 \E_U D_U\ge p^A D .
\end{equation}
We return to the general selection rule in Theorem~\ref{master} for the rest of the proof.

\subsection{Bounding the contribution of exceptional coordinates}

Fix $C=\max\{1,B_*/((1-\gamma)\theta)\}$. We prove~\eqref{eq:et} by induction
on the number of free coordinates. The claim is immediate if none are free.
Fix a feasible pinning $\tau$ with a nonempty set $S$ of free coordinates.
For any distribution $\nu$ with
$\operatorname{supp}(\nu)\subseteq\operatorname{supp}(\mu^\tau)$, put
\[
 F(\nu)=\KL{\nu}{\mu^\tau}-C\sum_{j\in S}e_j(\nu).
\]
We want to show $F(\nu)\le0$. When $U\subsetneq S$, pinning
the coordinates in $S\setminus U$ lets us apply the induction hypothesis.
When $U=S$, we will apply the same estimate twice.

\paragraph{Resampling the regular coordinates.}
Given $U$, put $T=T_0(U)$. Keep the values outside $T$ fixed and
resample $X_T$ from its conditional distribution under $\mu^\tau$.
The resulting distribution
\[
 L_U\nu=\nu_{S\setminus T}\,\mu^\tau_{T\mid S\setminus T}
 \qquad\text{satisfies}\qquad L_U(L_U\nu)=L_U\nu.
\]
Write $D_A(\nu)$ as in~\eqref{retainhyp}. Resampling $X_T$ preserves
the joint distribution of all coordinates outside $T$, including the
exceptional coordinates. By the chain rule~\eqref{eq:chain-rule},
$D_U(\nu)=D_T(\nu)+D_U(L_U\nu)$. For $j\in T$ we have
$e_j(L_U\nu)=0$. For $i\in U\setminus T$, the same identity on
$T\cup\{i\}$ gives
\[
 e_i(L_U\nu)\le D_{T\cup\{i\}}(L_U\nu)
 =D_{T\cup\{i\}}(\nu)-D_T(\nu).
\]
This difference is the expected marginal divergence at $i$ after fixing
the coordinates outside $T\cup\{i\}$.

Apply Proposition~\ref{localbound} to the regular blocks for $D_T(\nu)$,
and use its row for $\{i\}$ in each enlarged collection for the differences
above. In the regular estimate sum the output rows before maximising over
input cells. Apply~\eqref{smallat} within each non-singleton block and
average over the values outside the collection under $\nu$. By~\eqref{good} and~\eqref{bad},
\[
 D_T(\nu)\le\sum_{j\in S}g_j(U)e_j(\nu),\qquad
 \sum_{i\in U}e_i(L_U\nu)\le\sum_{j\in S}b_j(U)e_j(\nu).
\]

\paragraph{Closing the induction.}
For $U\subsetneq S$, apply induction to $L_U\nu$ conditional on the
values outside $U$ and average over those values. This gives
$D_U(L_U\nu)\le C\sum_{i\in U}e_i(L_U\nu)$.
For $U=S$ the difference between the two sides is exactly $F(L_S\nu)$.
Writing $q=\Pr(U=S)$, block factorisation and the column bounds give
\[
 \theta\KL{\nu}{\mu^\tau}\le\E_U D_U(\nu)
 \le (B_*+C\gamma\theta)\sum_{j\in S}e_j(\nu)+qF(L_S\nu).
\]
Since $B_*+C\gamma\theta\le C\theta$, we have
$\theta F(\nu)\le qF(L_S\nu)$, with the right side taken as zero if $q=0$.

Suppose $q>0$ and put $\nu'=L_S\nu$. If every coordinate is regular when $U=S$,
then $\nu'=\mu^\tau$ and $F(\nu')=0$. Otherwise fix an exceptional coordinate $i$.
Its diagonal entry in~\eqref{Gformula} gives $b_i(S)\ge1$, so
$q\le\E_U b_i(U)\le\gamma\theta<\theta$.
Applying the estimate again, now to $\nu'$, gives
\[
 \theta F(\nu')\le qF(L_S\nu')=qF(\nu').
\]
Thus $F(\nu')\le0$ in either case, and hence $F(\nu)\le0$ as required.

\paragraph{Mixing after every coordinate has been updated.}
Write $K=K_*$ for the bound on the increase in conditional
probabilities in Theorem~\ref{master}. Suppose~\eqref{eq:et} holds
with constant $C\ge1$ on $k\ge1$ free coordinates.
For $P=k^{-1}\sum_i P_i$, convexity and the chain rule~\eqref{eq:chain-rule} give
\[
 \KL{\nu P}{\mu^\tau}\le D-k^{-1}\sum_i e_i\le(1-1/(Ck))D.
\]
Start from any feasible configuration and run \GL for
$\lceil k\log(2k/\varepsilon)\rceil$ updates. By the union bound,
the probability that some coordinate has never been chosen is at most
$\varepsilon/2$.

Fix a sequence of updates that visits every coordinate and a feasible
configuration $y$. Consider the last update of each coordinate, in
chronological order. For the chain to end at $y$, each such update
must set $X_i=y_i$. Given the history up to this update, the probability
of doing so is at most $K$ times the probability of $X_i=y_i$ under
$\mu^\tau$ conditional on the final values already fixed. Multiplying
these bounds gives an upper bound of $K^k\mu^\tau(y)$ on the probability
of ending at $y$. Infeasible configurations have probability zero.
Averaging over all sequences that visit every coordinate gives a
distribution with relative entropy at most $k\log K$ with respect to $\mu^\tau$.

With $t$ more independent updates, the total variation error is at most
\[
 \varepsilon/2+\sqrt{\tfrac12 k\log K\,\exp(-t/(Ck))}
\]
by Pinsker's inequality~\eqref{eq:pinsker}. Taking $t=\lceil Ck\log(2k(1+\log K)/\varepsilon^2)\rceil$ suffices. For blocks with $k\le m$ and fixed $K_0,C_0$, we can thus fix a common integer $t_m\ge1$ at which every start is within $1/8$ of the reference distribution. The $t_m$-step kernel contracts total variation by a factor at most $1/4$, since any two rows are that close. Any two feasible configurations can therefore be joined by at most $2t_m$ single-coordinate changes. Indeed, the two rows have a common reachable configuration and the updates are reversible.

As $\log K_*\le c n^d$, these two stages cost $O(n\log(n/\varepsilon))$ updates on the original system. This completes the proof of Theorem~\ref{master}.

\paragraph{Which part of the argument is needed?}
The theorem permits $U=V'$ with probability one. In that case $\theta=1$ and no entropy estimate for a random subset is needed. If all blocks are singletons and there are no exceptions, the proof reduces to Proposition~\ref{localbound}. Mutual preferences admit this shorter proof. We also check~\eqref{eq:ei} and the independent selection argument to exhibit the common hypotheses explicitly. For colourings, leaving a small fraction of the coordinates free allows us to control the sizes of strongly interacting groups and the total cost of the exceptional coordinates.

\paragraph{Why the choice of $U$ must determine the partition.}
When $U=S$, applying the estimate twice requires the same regular
set both times, so that $L_S\nu'=\nu'$. To see why this matters,
consider $n$ fair binary variables that are all equal. Leave all
coordinates free and choose a uniformly random pair as exceptions.
Each tested collection has at least one coordinate pinned outside it,
so the conditional distribution is concentrated on one configuration.
Singleton blocks with $\Gamma=2\Id$ give $\E b_j=4/n$ and $\E g_j\le2$.
Every nonempty feasible pinning also determines the configuration.
Yet the unpinned distribution has two feasible configurations, and
the point mass at either has $D=\log 2$ and $e_i=0$ for every $i$.

If every pinned support is known separately to be connected by single-coordinate
changes, random partitions independent of the configuration and of $\nu$
are allowed, with~\eqref{columnbudget} averaged over the partition as well.
Indeed, then the maximum $C_*$ of the optimal tensorisation constants over
pinnings is finite by Section~\ref{small}. On this fixed finite instance
the probability ratios are bounded, and maximal correlation one would give
two nonconstant functions of distinct coordinates equal almost surely after rescaling.
Their common value cannot change along a path of single-coordinate changes, contradicting
connectivity. Now apply $C_*$ to $L_U\nu$ conditional on the values outside $U$ for
every $U$, including the full set. Averaging the local estimates gives
$\theta D\le(B_*+C_*\gamma\theta)\sum_j e_j$.
Optimality gives $C_*\le B_*/((1-\gamma)\theta)$, taking the optimal
constant on a singleton support to be zero.

\paragraph{Reading guide.}
Sections~\ref{sec:tv}--\ref{sec:potts} verify the hypotheses for colourings. Section~\ref{sec:model} verifies the same hypotheses for mutual preferences. Section~\ref{sec:sharp} refines the constant for that model. Section~\ref{sec:delete} studies the limits of a deletion argument.

\section{From direct total variation influences to the criterion}\label{sec:tv}
We now give sufficient conditions for passing from uniform entropic
independence to approximate entropy tensorisation. Fix any feasible
pinning $\tau$ and let $V'$ denote the free coordinates.
For each $i\in V'$, write $P_i(x,\cdot)=\mu^\tau_i(\cdot\mid x_{-i})$
for the distribution used to update coordinate $i$. We require the
same bounds after every feasible pinning.

\paragraph{1. Bounded total direct influence.}
Recall that $d_{i\leftarrow j}$ is the largest total variation
distance between $P_i(x,\cdot)$ and $P_i(y,\cdot)$ over feasible
$x_{-i},y_{-i}$ that agree at every coordinate except possibly $j$. Put
\begin{equation}\label{row}
 J_{ii}=0,\qquad J_{ij}=\max\{d_{i\leftarrow j},d_{j\leftarrow i}\},
 \qquad \max_i\sum_j J_{ij}\le L .
\end{equation}
We may take $L\geq1$. Further pinning only restricts the pairs
$x_{-i},y_{-i}$ in the maximum, so the same matrix $J$ bounds
the influences among the remaining free coordinates.

\paragraph{2. Bounded increase in probability.}
For every free coordinate $i$, every value $z$ and every feasible $x_{-i}$,
assume that
\begin{equation}\label{dom}
 P_i(x,z)\le K\mu^\tau_i(z)\qquad(K\geq 1).
\end{equation}
This permits $P_i(x,z)=0$ even when $\mu^\tau_i(z)>0$. By averaging,
the same bound holds when we pin only some of the other coordinates.

\paragraph{3. A bound on pairwise dependence.}
Let $\mc_{\mu^\tau}(i,j)$ be the largest absolute correlation between
a function of $X_i$ and a function of $X_j$, each with positive
variance. Set it to zero if either variable is constant. Assume
\begin{equation}\label{pair}
 \mc_{\mu^\tau}(i,j)\le r<1\qquad(i\ne j).
\end{equation}
This bound includes dependence transmitted through other free
coordinates.

\begin{corollary}[Bounded direct influence]\label{main}
Assume \eqref{row}--\eqref{pair} and uniform entropic independence \eqref{eq:ei}. Then \eqref{eq:et} holds with $C=C(A,L,K,r)$, independent of $n$, the number of neighbours, the alphabet sizes and the smallest positive probability. From any feasible initial configuration, \GL reaches total variation error $0<\varepsilon\le1/2$ in
\[
 O_{A,L,K,r}\big(n\log(n/\varepsilon)\big)
\]
updates. The same conclusions apply after pinning, with the number of free coordinates in place of $n$ when nonzero.
\end{corollary}

\noindent
To prove Corollary~\ref{main}, leave each coordinate of $V'$ free
independently with probability $p$. By~\eqref{potts:retain}, the
first condition of Theorem~\ref{master} holds with $\theta=p^A$.
For the second, we must bound the two coefficients $g_j(U)$ and
$b_j(U)$ in~\eqref{good} and~\eqref{bad}. The difficulty is to
bound the sum in $b_j(U)$ over \emph{all} exceptional coordinates
that can influence $j$.

\subsection{Selecting regular blocks using boundary scores}\label{sec:erase}

Choose $m=\max\{1,\lfloor A\rfloor\}$, so $m+1>A$. We fix a small
constant $\xi>0$ depending only on $m,K,r,L$, and then choose $p$.
Set $\zeta=\xi/(1+m^2)$. For $F\subseteq U$ and $j\in U\setminus F$,
write $d_F(j)=\sum_{u\in F}J_{uj}$. The sum of these weights over
$j$ measures the total direct influence across the boundary of $F$.

\begin{lemma}[Boundary scores]\label{erasure}
For each $U$ there are scores $z_i=z_i(U)\in[0,1]$, zero outside
$U$, with the following properties. The coordinates of score $1$
are exceptional. The other coordinates in $U$ partition into
regular blocks $C$ of size at most $m$. All coordinates in $C$
have the same score $z_C$, and
\begin{equation}\label{scorecuts}
 \sum_{j\in U\setminus C}d_C(j)\leq\xi,\qquad
 \sum_{j\in U\setminus C}d_C(j)z_j\leq\xi z_C .
\end{equation}
For every $i\in V'$, $\E_U z_i\leq(mL/\zeta)^m p^{m+1}$.
\end{lemma}

The first bound controls the interaction of $C$ with all other
free coordinates. The second gives a stronger bound when $z_C$
is small. In particular, the total influence on $C$ from
exceptional coordinates is at most $\xi z_C$, since each has
score $1$.

\begin{proof}
For nonempty $F\subseteq U$, define $s_U(F)$ recursively,
starting with the largest sets, by
\[
 s_U(F)=
 \begin{cases}
  1, & |F|>m,\\[2pt]
  \displaystyle\frac{1}{\zeta}
     \sum_{j\in U\setminus F}d_F(j)\,s_U(F\cup\{j\}),& |F|\leq m.
 \end{cases}
 \qquad
 z_i=\min\Bigl\{1,\min_{i\in F\subseteq U}s_U(F)\Bigr\}
 \quad(i\in U).
\]
An empty sum is zero. The minimum allows us to group $i$ with
coordinates that interact strongly with it.

\paragraph{A minimising set.}
For $z_i<1$ with $i\in U$, choose a set $D$ of largest cardinality
among the minimisers containing $i$. Then $|D|\leq m$. For each
$j\in U\setminus D$, the set $D\cup\{j\}$ contains both $i$ and
$j$, so its score is at least $z_i$ and at least $z_j$.
Using these bounds separately in the recursion gives
\[
 z_i\sum_{j\in U\setminus D}d_D(j)\leq\zeta z_i,\qquad
 \sum_{j\in U\setminus D}d_D(j)z_j\leq\zeta z_i.
\]
If $z_i>0$, the first inequality gives $\sum_{j\in U\setminus D}d_D(j)
\leq\zeta$. If $z_i=0$, every extension $D\cup\{j\}$ has strictly
positive score by the choice of $D$. The recursion then forces
$d_D(j)=0$ for every $j\in U\setminus D$.

\paragraph{Disjoint blocks.}
The minimising sets may overlap. To obtain a partition, join
$u,v\in U$ whenever $J_{uv}>\zeta$. No such edge leaves $D$,
so the component $C$ containing $i$ lies in $D$. Each $u\in C$
has $z_u\leq s_U(D)=z_i<1$. Repeating the argument from $u$
gives $z_i\leq z_u$. Thus every component containing a coordinate
of score less than $1$ is a regular block with a common score
$z_C$ and size at most $m$.

Passing from $D$ to $C$ adds at most $m^2$ boundary pairs
between $C$ and $D\setminus C$. Each has weight at most $\zeta$,
and its endpoint in $D\setminus C$ has score at most $z_C$.
The two bounds for $D$ therefore give~\eqref{scorecuts}, since
$(1+m^2)\zeta=\xi$.

\paragraph{Expected score.}
On $i\in U$, expand $s_U(\{i\})$. Each nonzero term adds $m$
distinct coordinates to $\{i\}$, one at a time. At each step
the total weight of the possible extensions in $V'$ is at most
\[
 \frac{1}{\zeta}\sum_{j\in V'\setminus F}d_F(j)
 \leq \frac{|F|L}{\zeta}\leq\frac{mL}{\zeta}.
\]
Each sequence contributes only when all $m+1$ coordinates,
including $i$, are free. This occurs with probability $p^{m+1}$.
Summing over the sequences and using $z_i\leq s_U(\{i\})$ on
$i\in U$ proves the expectation bound.
\end{proof}

\subsection{From direct influences to conditional marginals}\label{paths}

The entries of $J$ compare two choices of $x_{-i}$ that differ in one coordinate.
In Section~\ref{sec:test} we reveal a whole block while other
blocks may still be free. To relate the two comparisons, partition
the free coordinates into blocks of size at most $m$ and set
\[
 S_{CC}=0,\qquad S_{CF}=\sum_{u\in C,\,v\in F}J_{uv}
 \quad(C\ne F),\qquad K_b=K^m.
\]
A full conditional probability of a block is at most $K_b$ times
its marginal probability after any prior pinning outside the block.
Indeed, expose the coordinates of the block in the same order
in both probabilities and apply~\eqref{dom} to each factor.

\begin{lemma}[Influence between blocks]\label{pathlemma}
There is $a=a(m,K,r)$ such that, if $aS$ has spectral radius
less than $1$, then for any distinct free blocks $C,F$ and
any feasible values $y,y'$ of $X_F$,
\[
 \bigl\|\mu^\tau_C(\cdot\mid X_F=y)-\mu^\tau_C(\cdot\mid X_F=y')\bigr\|_{\TV}
 \leq\mathcal D_{CF},\qquad
 \mathcal D=(\Id-aS)^{-1}-\Id .
\]
The same bound holds after any further feasible pinning of
whole blocks other than $C,F$.
\end{lemma}

\begin{proof}
First fix all coordinates outside $F$. By Section~\ref{sec:global},
there is a common time $t_m$ at
which the single-coordinate heat bath on any pinned block of
size at most $m$ contracts total variation distance by a factor
of at most $1/4$. Any two feasible configurations on that block
that agree outside the block can be joined by at most $2t_m$ feasible
single-coordinate changes.

Take two feasible configurations agreeing outside $F$ and join
them by such a path inside $F$. At a step changing $v\in F$,
let $\lambda,\lambda'$ be the two full conditional distributions on $C$
and let $d=\|\lambda-\lambda'\|_{\TV}$. They share the current value of
$X_C$, so $d<1$. Their normalised pointwise minimum is within
distance $d$ of each, since the common mass is $1-d$.

Start the two chains on $C$ from the same draw from this common
distribution. Until they disagree, choose the same coordinate
and couple the new values maximally. The probability of a first
disagreement at each step, conditional on agreement so far, is
at most $\sum_{u\in C}J_{uv}$. After $t_m$ steps each chain is
within $d/4$ of its own equilibrium. The triangle inequality gives
\[
 d\leq d/2+t_m\sum_{u\in C}J_{uv}.
\]
Summing along the path bounds the change in the full conditional
distribution on $C$ by $bS_{CF}$, where $b=4t_m^2$.

\paragraph{Leaving the other blocks free.}
For a function $f$ on the support, let $\delta_B f$ be the
largest absolute difference of $f$ between configurations
agreeing outside $B$. Write $\delta f=(\delta_B f)_B$ and
$Q_C f(x)=\E_{\mu^\tau}[f(X)\mid X_{-C}=x_{-C}]$.
With $\mathbf e_C$ the coordinate vector at $C$, we claim
\[
 \delta(Q_C f)\leq\delta f-(\Id-2bS)\mathbf e_C\,\delta_C f
 \quad\text{entrywise}.
\]
Indeed, $\delta_C(Q_C f)=0$. For $B\ne C$, start with two
configurations differing only on $B$ and couple their updates
of $C$ maximally. On agreement, the change in $f$ is at most
$\delta_B f$. On disagreement, undo the first update, pass
between the original configurations and perform the second
update. This gives a feasible path changing $C,B,C$ in turn.
Its two extra changes cost at most $2\delta_C f$ and are needed
with probability at most $bS_{BC}$.

Set $h=\lceil3K_b\rceil$, $a=2bh$ and $R=(\Id-2bS)^{-1}$.
The spectral hypothesis gives $R\geq\Id$ entrywise by the power
series. Multiplication by $R$ yields
\[
 R\delta(Q_C f)\leq R\delta f-\mathbf e_C\,\delta_C f .
\]
Freeze $F$ and let $Q$ be the uniform average of the updates of
all other blocks. By convexity of each oscillation,
$R\delta(Qf)\leq R\delta f$. For an event indicator $f$ on $C$,
we have $\delta f\leq\mathbf e_C$. Thus for every $k\geq 0$,
\[
 \delta_F(Q^k f)\leq [R\delta(Q^k f)]_F
 \leq [R\delta f]_F\leq R_{FC}.
\]
For each fixed value of
$X_F$, the iterates converge to the conditional probability of
the event. Indeed, every feasible single-coordinate move is
possible in a block update, the support is connected
by~\eqref{smallgap}, and there are positive holding probabilities.
Thus two values of $X_F$ compatible with the same values outside $F$ give
probabilities differing by at most $R_{FC}$.

\paragraph{Comparing arbitrary feasible values.}
Form a graph on the feasible values of $X_F$. Join two values
if both are compatible with the same configuration outside $F$.
The resulting graph is connected by projecting feasible paths.
Each closed neighbourhood has marginal probability at least
$1/K_b$. Indeed, fix values outside $F$ that are compatible with
the centre of the neighbourhood.
The conditional distribution on $F$ is supported in that
neighbourhood and is bounded by $K_b$ times its marginal.
Along a shortest path, the closed neighbourhoods of every
third vertex are disjoint. Thus the path has at most $h$ edges.
Taking the supremum over events on $C$ gives the bound
$hR_{FC}\leq\mathcal D_{CF}$ by symmetry and
$h(2b)^k\leq a^k$ for $k\geq1$. Pinning further blocks
restricts $S$ to a principal submatrix, which only removes
nonnegative terms from the power series.
\end{proof}

\subsection{Bounding the contribution of all exceptional coordinates}\label{sec:score-columns}

We apply Lemma~\ref{pathlemma} to the two collections in
Section~\ref{sec:which}. Let $M$ be the matrix $S$ for the regular
blocks alone. For each exceptional coordinate $i$, include
$\{i\}$ as one additional block and write
\[
 S_i=\begin{pmatrix}M&v_i\\v_i^{\mathsf T}&0\end{pmatrix},
 \qquad v_i(C)=d_C(i).
\]
In either collection we pin all coordinates outside the collection.
The matrices depend only on $J$ and $U$, so the estimates below
hold for every feasible choice of the pinned values.

\paragraph{Controlling the inverses.}
Let $S$ be $M$ or any $S_i$. By~\eqref{scorecuts}, each regular
row sums to at most $\xi$. The extra row sums to at most $L$.
For $t>0$ put $w_t=1+2tL$. Let $u$ equal $1$ on regular blocks
and $w_t$ on the extra block, if present. If $t\xi w_t\leq1/2$,
then $tSu\leq u/2$. Indeed, a regular entry is at most $t\xi w_t$
and the extra entry is at most $tL$. Consequently $tS$ has spectral
radius at most $1/2$, and summing powers gives
\[
 (\Id-tS)^{-1}\mathbf 1\leq 2u .
\]

\paragraph{Verifying the local tests.}
Apply this estimate with $t=a$ from Lemma~\ref{pathlemma}.
The row sums of $\mathcal D$ are at most $W=2w_a$.
Use one active group containing all values of each block.
Let $P_0$ be the blocks revealed initially and let $P$ be the
blocks revealed so far. As in Section~\ref{sec:test}, write
$\pi_C^P(x)$ for the probability of $X_C=x$ under $\mu^\tau$
given the revealed values. Use this probability as the baseline
before revealing $F$. Lemma~\ref{pathlemma} and averaging over
the values of $X_F$ give
\[
 \sum_x\big|\pi_C^P(x\mid X_F=y)-\pi_C^P(x)\big|
 \leq 2\mathcal D_{CF}.
\]
For $x$ with $\pi_C^P(x)>0$, Bayes' rule gives
\begin{align*}
 \sum_y\pi_F^P(y)\big|\pi_C^P(x\mid X_F=y)-\pi_C^P(x)\big|
 &=\pi_C^P(x)\sum_y\big|\pi_F^P(y\mid X_C=x)-\pi_F^P(y)\big|\\
 &\leq 2K_b\pi_C^{P_0}(x)\mathcal D_{FC}.
\end{align*}
If $\pi_C^P(x)=0$, the left side vanishes directly. Summing over
$F$ and using symmetry gives~\eqref{rowtest} with $w=2K_bW$.
In~\eqref{coltest} the active matrix is $2\mathcal D$ and the
residual matrix is zero. Thus~\eqref{matrix} gives
$T=U_0=c\mathcal D$ with $c=4+64K_bW$.

Set $\lambda=a(1+2c)$. We can now fix $\xi>0$ so that
$t\xi w_t\leq1/2$ for both $t=a$ and $t=\lambda$, as neither
depends on $\xi$ or $p$. If $\sigma$ is the spectral radius of
$S$, then $\lambda\sigma\leq1/2$, so the spectral radius of
$2T$ is at most $2ca\sigma/(1-a\sigma)<1$. Hence
\[
 (\Id-2T)^{-1}=(\Id-aS)(\Id-\lambda S)^{-1}
 \leq H(S),\qquad H(S):=(\Id-\lambda S)^{-1},
\]
entrywise. Using $2T(\Id-2T)^{-1}=(\Id-2T)^{-1}-\Id$
in~\eqref{Gformula} with $s=1$ gives $\Gamma\leq C'H(S)$, where
$C'=2+\Lambda(1,K_b)=2+6K_b$. This bound also covers the
dummy column of each block.

\paragraph{Summing before taking expectations.}
By symmetry, the column sums of $H(M)$ are at most $2$.
For a regular block $C$ we must also sum its contributions
from the separate matrices $H(S_i)$. Write $B_0$ for the
exceptional coordinates and put
\[
 Z=(z_C)_{C\text{ regular}},\qquad
 x_C=\sum_{i\in B_0}H(S_i)_{Ci}.
\]
Since exceptional coordinates have score $1$, the second
inequality in~\eqref{scorecuts} says precisely that
\[
 MZ+\sum_{i\in B_0}v_i\leq \xi Z.
\]
Taking the regular entries of column $i$ in
$(\Id-\lambda S_i)H(S_i)=\Id$ and summing over $i$ gives
\[
 x=\lambda Mx+\lambda\sum_{i\in B_0}v_i H(S_i)_{ii}.
\]
Each diagonal entry here is at most $2w_\lambda$. Therefore
\[
 (\Id-\lambda M)x
 \leq 2w_\lambda\lambda\sum_{i\in B_0}v_i
 \leq 2w_\lambda(\Id-\lambda M)Z ,
\]
where the last step uses $\lambda\xi\leq1$.
Multiplying by the nonnegative inverse $H(M)$ gives
$x\leq 2w_\lambda Z$. This accounts for the entire sum,
including influences transmitted through regular blocks.

\paragraph{Completing the proof of Corollary~\ref{main}.}
The bounds~\eqref{dom} and~\eqref{pair} supply the small-block
constant $C_0$ of Section~\ref{sec:which}, uniformly over all
pinnings. For regular $j\in C$, symmetry of $H(S_i)$ gives
$b_j(U)\leq C_0C'x_C$. For exceptional $j$, only its own
diagonal contributes to~\eqref{bad} and $z_j=1$. Thus
\[
 g_j(U)\leq 2C_0C',\qquad
 b_j(U)\leq 2C_0C'w_\lambda z_j(U)
 \qquad(j\in V').
\]
All constants are fixed before we choose $p$. By
Lemma~\ref{erasure} and $m+1>A$, we can choose $p\in(0,1)$
depending only on $A,L,K,r$ so that
\[
 \E_U b_j(U)\leq 2C_0C'w_\lambda(mL/\zeta)^m p^{m+1}
 \leq \tfrac12 p^A .
\]
This proves~\eqref{columnbudget} with $\gamma=1/2$ and
$B_*=2C_0C'$. Theorem~\ref{master} gives tensorisation and,
by~\eqref{dom} with $K_*=K$, the asserted mixing bound.
\hfill$\square$

\section{From spectral independence to marginal entropy}\label{sec:si-direct}

We now give a sufficient condition for the entropic independence
assumption in Corollary~\ref{main}. Suppose that, under every
feasible pinning $\tau$, the following form of spectral independence
holds for all real-valued functions $f_i$ of individual free coordinates,
\begin{equation}\label{si}
 \Var_{\mu^\tau}\Big(\sum_i f_i(X_i)\Big)
 \le(1+s)\sum_i\Var_{\mu^\tau}(f_i(X_i)).
\end{equation}
The argument below allows arbitrarily small marginal probabilities. We first
control the exponential moments of sums of bounded functions of individual coordinates. This
will account for moderate changes in the marginal probabilities. A separate
estimate handles large increases in a marginal probability.

\begin{proposition}\label{prop:si-direct}
Let $\mu$ be a distribution on a finite product space with arbitrary
support. Assume~\eqref{si} under every feasible pinning $\tau$.
Suppose also that for each such pinning, each free coordinate $i$,
each feasible $x_{-i}$ and each value $z$,
\begin{equation}\label{dominate}
 \mu^\tau(X_i=z\mid X_{-i}=x_{-i})\le K\mu^\tau_i(z)
\end{equation}
for a common $K\ge 1$. Set
\[
 T=1+s,\qquad c=2e^2K^2T^2,\qquad A=1+(1+K/2)c.
\]
Then for every feasible pinning $\tau$ and every distribution $\nu$
with $\operatorname{supp}(\nu)\subseteq\operatorname{supp}(\mu^\tau)$,
\begin{equation}\label{eq:si-ei}
 \sum_i\KL{\nu_i}{\mu^\tau_i}\le A\KL{\nu}{\mu^\tau}.
\end{equation}
\end{proposition}

\begin{proof}
Fix a feasible pinning $\tau$ with $N\ge1$ free coordinates.
Write $\mu^{\tau,\sigma}$ for the distribution after a further
feasible pinning $\sigma$. We take ratios only at values with
positive probability under the relevant reference distribution.
Averaging~\eqref{dominate} conditional on $\sigma$ and then applying
the hypothesis under the combined pinning gives, for each free $i$,
\begin{equation}\label{eq:si-comparison}
 \mu^{\tau,\sigma}_i(z)\le K\mu^\tau_i(z),\qquad
 \mu^{\tau,\sigma}(X_i=z\mid X_{-i})\le K\mu^{\tau,\sigma}_i(z).
\end{equation}

\paragraph{Bounded functions of individual coordinates.}
Let $H=\sum_i h_i(X_i)$ with $|h_i|\le1$, and put
$B_0=\sum_i\E_{\mu^\tau_i}h_i^2$. We claim that for $0\le t\le1$,
\begin{equation}\label{eq:si-mgf}
 \log\E_{\mu^\tau} e^{t(H-\E_{\mu^\tau} H)}\le ct^2 B_0/4 .
\end{equation}
Define the tilted distribution $\lambda(x)=\mu^\tau(x)e^{tH(x)}/\E_{\mu^\tau} e^{tH}$.
It has the same support as $\mu^\tau$. Write $\lambda^\sigma$ for
its conditional distribution given $\sigma$.
Given all coordinates except $i$, the tilt multiplies the conditional
probabilities by $e^{t h_i}$ followed by normalisation. The resulting
ratio is at most $e^2$. By \eqref{eq:si-comparison}, averaging under
$\lambda^\sigma$ gives $\lambda_i^\sigma(z)\le e^2K\mu^{\tau,\sigma}_i(z)$. Thus
\begin{equation}\label{eq:si-chi}
 \E_{\mu^{\tau,\sigma}_i}\left(\frac{\lambda_i^\sigma}{\mu^{\tau,\sigma}_i}-1\right)^2
 \le 2e^2 K\KL{\lambda_i^\sigma}{\mu^{\tau,\sigma}_i}.
\end{equation}
Indeed $x\log x-x+1$ has second derivative at least $1/(e^2K)$
on $(0,e^2K]$ and vanishes to first order at $1$.

\paragraph{Revealing the coordinates.}
Draw $X$ from $\lambda$ and independently choose a uniform random ordering
of the $N$ coordinates. Just before step $k$, let $\sigma$ record the values
already revealed and let $i$ be the next coordinate. For each remaining coordinate $j$
put
\[
 u_j^\sigma(z)=\E_{\mu^{\tau,\sigma}}[H\mid X_j=z]-\E_{\mu^{\tau,\sigma}}H,\qquad
 v_j^\sigma=\E_{\mu^{\tau,\sigma}_j}(u_j^\sigma)^2 .
\]
The change in the reference conditional expectation of $H$ at this step
is $u_i^\sigma(X_i)$. Its expected value given the history and $i$ is
$\E_{\lambda_i^\sigma}u_i^\sigma$. Since $\E_{\mu^{\tau,\sigma}_i}u_i^\sigma=0$,
Cauchy--Schwarz and \eqref{eq:si-chi} bound its absolute value by
$\sqrt{2e^2K\KL{\lambda_i^\sigma}{\mu^{\tau,\sigma}_i}\,v_i^\sigma}$.
Telescope the changes from $\E_{\mu^\tau} H$ to $H(X)$ and apply
Cauchy--Schwarz over all steps and histories. The chain rule~\eqref{eq:chain-rule} sums the
expected conditional divergences to $\KL{\lambda}{\mu^\tau}$ for every order. Hence
\begin{equation}\label{eq:si-telescope}
 |\E_\lambda H-\E_{\mu^\tau} H|^2
 \le 2e^2K\KL{\lambda}{\mu^\tau}\sum_{k=1}^N\E[v_i^\sigma],
\end{equation}
where $i$ and $\sigma$ in the summand refer to step $k$.

For a fixed history with remaining set $S$, the definition of $u_j^\sigma$
and \eqref{si} give
\[
 \sum_{j\in S}v_j^\sigma
 =\operatorname{Cov}_{\mu^{\tau,\sigma}}
 \left(H,\sum_{j\in S}u_j^\sigma(X_j)\right)
 \le\sqrt{\Var_{\mu^{\tau,\sigma}}(H)\,T\sum_{j\in S}v_j^\sigma}.
\]
Another application of \eqref{si}, followed by \eqref{eq:si-comparison},
therefore gives
\[
 \sum_{j\in S}v_j^\sigma
 \le T\Var_{\mu^{\tau,\sigma}}(H)
 \le T^2\sum_{j\in S}\E_{\mu^{\tau,\sigma}_j}h_j^2
 \le KT^2\sum_{j\in S}\E_{\mu^\tau_j}h_j^2 .
\]
Given the history, $i$ is uniform in $S$. Before the history is sampled,
$S$ is a uniform subset of size $N-k+1$. Consequently
$\E[v_i^\sigma]\le KT^2 B_0/N$ at each step.
Substitution into \eqref{eq:si-telescope} gives
$|\E_\lambda H-\E_{\mu^\tau} H|^2\le c B_0\KL{\lambda}{\mu^\tau}$.
Writing $d=\KL{\lambda}{\mu^\tau}$, the defining identity for the tilt now yields
\[
 \log\E_{\mu^\tau} e^{t(H-\E_{\mu^\tau} H)}
 =t(\E_\lambda H-\E_{\mu^\tau} H)-d\le t\sqrt{cB_0 d}-d\le ct^2 B_0/4 .
\]
This proves \eqref{eq:si-mgf}. Both uses of spectral independence
concern only the pinned reference distributions $\mu^{\tau,\sigma}$.

\paragraph{Clipping the marginal ratios.}
Return to the arbitrary comparison distribution $\nu$ and write $D=\KL{\nu}{\mu^\tau}$.
For each value $z$ put $r_i(z)=\nu_i(z)/\mu^\tau_i(z)$ and take
$h_i(z)=\min\{r_i(z)-1,1\}$. Then $|h_i|\le1$ and
\[
 B=\E_\nu H-\E_{\mu^\tau} H
 =\sum_i\E_{\mu^\tau_i}[(r_i-1)h_i]\ge B_0 .
\]
The entropy variational inequality and \eqref{eq:si-mgf} give
$D\ge tB-ct^2B_0/4$. Taking $t=2/c\le1$ yields $B\le cD$.

\paragraph{Large marginal ratios.}
Set $\psi_i(z)=\log\max\{1,r_i(z)/2\}$. Since
$e^{\psi_i}-1=(r_i/2-1)_+\ge0$, conditioning on $X_{-i}$
and applying \eqref{eq:si-comparison} bounds
$\E_{\mu^\tau}[e^{\psi_i(X_i)}\mid X_{-i}]$ by
$1+K\E_{\mu^\tau_i}(r_i/2-1)_+$. Iterating over the coordinates gives
\[
 \log\E_{\mu^\tau}\exp\Big(\sum_i\psi_i(X_i)\Big)
 \le K\sum_i\E_{\mu^\tau_i}(r_i/2-1)_+\le KB/2 .
\]
Thus $\sum_i\E_{\nu_i}\psi_i\le D+KB/2$ by the entropy variational
inequality. Finally, for $x\ge0$ with $0\log0=0$,
\[
 x\log x-x+1
 \le (x-1)\min\{x-1,1\}+x\log\max\{1,x/2\}.
\]
For $0<x\le2$ this follows from $\log x\le x-1$. For $x>2$
it reduces to $x\log 2\le 2(x-1)$. Applying this inequality to $r_i$
and summing gives
\[
 \sum_i\KL{\nu_i}{\mu^\tau_i}
 \le B+\sum_i\E_{\nu_i}\psi_i
 \le D+(1+K/2)B\le A D .
\]
\end{proof}

\section{Applications to colourings and Potts models}\label{sec:potts}

Let $G=(V,E)$ be a finite simple graph. Each vertex $i$ has
a finite list $\mathcal L_i$ of colours. A colour $a\in\mathcal L_i$
has weight $w_i(a)>0$, normalised so that $\max_a w_i(a)=1$.
For each edge $ij$ choose a penalty $t_{ij}=t_{ji}\in[0,1]$
and set $t_{ij}=0$ for non-edges. The reference distribution is
\[
 \mu(x)\ \propto\ \prod_i w_i(x_i)\prod_{ij\in E}
 (1-t_{ij}\1_{\{x_i=x_j\}}).
\]
A penalty of one forbids agreement. Write $d_i=\sum_j t_{ij}$, $d_*=\max_i d_i$ and $W_i=\sum_a w_i(a)$.
\begin{corollary}[Weighted lists and mixtures of hard and soft edges]\label{pottscor}
Fix $\delta>0$ and $0<\eta<1$. Suppose that, for some $S>0$,
\[
 W_i\ge d_i+S,\qquad S\ge\delta d_*,\qquad
 t_{ij}\le(1-\eta)\max\{1,S\}.
\]
Uniform entropy tensorisation holds with a constant depending only on $\delta,\eta$. From any feasible initial configuration, \GL mixes to $\mu$ within total variation distance $\varepsilon$ in $O_{\delta,\eta}(n\log(n/\varepsilon))$ updates.
\end{corollary}
\begin{proof}
Fix a feasible pinning $\tau$. In $\mu^\tau$, the weight $w_i(a)$
is multiplied by the agreement factor for each pinned neighbour
of $i$ with colour $a$. Remove colours of weight zero and leave
the other weights on the same scale. Each removed edge $ij$
reduces the total weight at $i$ by at most $t_{ij}$, so the updated
weights and degrees still satisfy $W_i\ge d_i+S$.
A greedy colouring is feasible because each list contains more
colours than the vertex has neighbours along hard edges.

Put $\kappa=\min\{1/2,\delta/(1+\delta)\}$, $S_*=\max\{1,S\}$, $p_i(a)=w_i(a)/W_i$ and $b=\exp(-1/(\eta\kappa))$. For each feasible $x_{-i}$,
\[
 \Phi_i(x,a)=\prod_{j\ne i}(1-t_{ij}\1_{\{x_j=a\}}),\qquad
 P_i(x,a)=\frac{w_i(a)\Phi_i(x,a)}{\sum_c w_i(c)\Phi_i(x,c)} .
\]
The denominator is between $W_i-d_i\ge\max\{S,\kappa W_i\}$ and $W_i$. Thus
\[
 p_i(a)\Phi_i(x,a)\le P_i(x,a)\le\min\{1/S_*,p_i(a)/\kappa\}.
\]

\paragraph{Direct influence.}
Changing the colour at $j$ increases at most one unnormalised entry and decreases at most one other, each by at most $t_{ij}$. On the side with larger normaliser only the increased entry can have excess probability. It has excess at most $t_{ij}/S$. Hence $J_{ij}\le t_{ij}/S$ and the row bound holds with $L=\max\{1,1/\delta\}$.

\paragraph{Probability increase and pairwise dependence.}
The conditional probability of any one colour at a neighbour is at most $1/S_*$ even when only some of the other coordinates are pinned, by averaging. Exposing the neighbours successively, and using $\log(1-z)\ge-z/\eta$ for $0\le z\le1-\eta$, gives
\[
 \E_{\mu^\tau} \Phi_i(X,a)\ge\prod_{j\ne i}(1-t_{ij}/S_*)\ge b.
\]
This lower bound holds also conditional on $X_i=c$ for any supported $c$, since every exposure still has the same upper bound. Thus $\mu^\tau_i\ge bp_i$ and \eqref{dom} holds with $K=1/(\kappa b)$.

The kernel $Q_i(c,a)=\E_{\mu^\tau}[P_i(X,a)\mid X_i=c]$ dominates $bp_i(a)$, so contracts the range of functions by the factor $1-b$. This kernel draws $X_{-i}$ conditional on $X_i$, then resamples $X_i$ conditional on $X_{-i}$. On centred functions this operator is the composition of conditional expectation and its adjoint. Hence its largest eigenvalue is the squared maximal correlation between $X_i$ and $X_{-i}$. Test a centred eigenfunction using the range contraction. In particular $\mc_{\mu^\tau}(i,j)\le\sqrt{1-b}$ for every other vertex $j$. These arguments apply under all feasible pinnings.

\paragraph{External variance input.}
We use \href{\ssroot/optimal-coloring/Optimal/Field/Projected.lean}{Shao and Shi, \texttt{Optimal.Field.projected}}, commit \texttt{1d16bbf} of 14 December 2026. For each supported colour $a$ on the current list at $i$, attach a new leaf with singleton list $\{a\}$ and agreement factor $w_i(a)$. The product of these new edge factors is exactly the vertex weight. The effective spare at $i$ becomes $W_i-d_i$ and at the leaf it is $w_i(a)>0$. In their notation take $r_i=\kappa$ and auxiliary $w_i^{\rm aux}=\kappa W_i$ at the original vertex. At each leaf take $r=1$, auxiliary weight equal to its effective spare and zero observable. The attached leaves give their \texttt{HasLeaves} hypothesis. The auxiliary weights are positive and bounded by the effective spares. All lists embed in a common finite palette.

Dividing their inequality by the partition function and using centred functions on the original vertices gives \eqref{si} with $1+s=1/\kappa$. Proposition~\ref{prop:si-direct} supplies \eqref{eq:ei}, and Corollary~\ref{main} completes the proof.
\end{proof}

\paragraph{Proper colourings.}
Taking $t_{ij}=1$ on edges and $S\ge\max\{2,\delta\Delta\}$ gives the weighted proper list-colouring bound. With all weights one and full lists it suffices that $q\ge\Delta+2$ and $q\ge(1+\delta)\Delta$. The direct bound is then $J_{ij}\le1/(q-\Delta)$ on an edge. Agreement with a neighbour is forbidden, yet the row sum is at most $\Delta/(q-\Delta)\le1/\delta$. This illustrates the gain over a finite log-odds hypothesis.

\paragraph{Scope and related work.}
Shao and Shi's \href{\ssroot/paper/v3.pdf}{v3 announcement, Theorems B and E}, already gives the ordinary-colouring result. Their Theorem F(ii) gives polynomial mixing at the effective-degree threshold for fixed palette size and agreement factors bounded below by a positive constant. The proposed extension here requires surplus, and allows weighted lists and mixed hard and soft edges. It gives no degree-independent bound at additive surplus two alone.

\paragraph{A mixture of hard and soft constraints.}
Make the edges of a cubic graph hard and give every remaining pair penalty $1/n$. The effective degree is below four despite the complete interaction graph. Six unit-weight colours suffice with $S=2$ and $\delta=\eta=1/2$.

\section{Mutual preferences with unequal probabilities and rewards}\label{sec:model}

Let $G=(V,E)$ be a finite simple graph. Person $i$ chooses a neighbour or abstains, denoted by $0$. Let $p_i$ be the distribution of the choice at $i$ before rewards are applied, with $p_i(a)>0$ for every option $a$. A pair $ij\in E$ receives a reward $R_{ij}=R_{ji}\ge1$ if they choose each other. The reference distribution is
\[
 \mu(x)\ \propto\ \prod_i p_i(x_i)
       \prod_{ij\in E} R_{ij}^{\1_{\{x_i=j,\ x_j=i\}}}.
\]
Write $R=\max(\{1\}\cup\{R_{ij}:ij\in E\})$, $t_{ij}=R_{ij}-1$ on edges and zero elsewhere. An absent option has probability zero throughout. Entries of $\mathsf A$ and $\beta$ indexed by $0$ or a non-edge are zero. Put
\[
 \beta_{ij}=t_{ij}p_i(j),\qquad
 \mathsf A_{ij}=\beta_{ij}p_j(i)=\mathsf A_{ji}.
\]
Choose numbers $a_i>0$ such that $\beta_{ij}\le a_i$ for every $j$. Our hypothesis for this section is
\begin{equation}\label{smallalpha}
 \alpha=\max_i a_i\le1/128 .
\end{equation}
For example, with $d_i$ neighbours and uniform probabilities we may take $a_i=R/(d_i+1)$. The bound concerns the bonus multiplied by the probability of selecting its particular recipient.

\paragraph{What pinning does.}
If $j$ is pinned to choose $i$, multiply the weight of option $j$
at $i$ by $R_{ij}$. Renormalise the weights at each free coordinate.
A person who has been pinned remains a possible choice, but only
pairs of free people can still interact. The updated probability
$p_i(a)$ of choosing any free neighbour $a$ can only decrease.
Thus the entries of $\beta$ and $\mathsf A$ on the remaining pairs cannot
increase, and the same bounds $a_i$ apply.

Fix any feasible pinning $\tau$, including the empty pinning.
Let $V'$ be the set of free coordinates, with distribution $\mu^\tau$.
Use $p_i$ for the updated probabilities. In the next calculations
we sum only over free neighbours. To compare matrices before and
after pinning, we set entries at removed indices to zero. We have
\begin{equation}\label{anorm}
 \sum_j \mathsf A_{ij}\le\alpha,\qquad
 \sum_j\frac{\mathsf A_{ij}}{a_j}\le 1,\qquad
 B=(\Id-2\mathsf A)^{-1}=\sum_{k\ge0}(2\mathsf A)^k .
\end{equation}
Indeed $\mathsf A_{ij}=p_i(j)\beta_{ji}$. Both row and column sums of $B$ are at most $1/(1-2\alpha)$.

\paragraph{Probabilities of individual choices.}
For $a$ any option at $i$, define the bonus term to be zero when $a$ is not a free neighbour. The conditional probability is
\[
 P_i(x,a)=\frac{p_i(a)+\beta_{ia}\1_{\{a\in V',\ x_a=i\}}}{Z_i(x)},\qquad
 Z_i(x)=1+\sum_{j\in V'}\beta_{ij}\1_{\{x_j=i\}} .
\]
For free $i,j$, averaging the numerator gives
$\mu^\tau_i(j)\le p_i(j)+\beta_{ij}\mu^\tau_j(i)$.
Apply the same upper bound with $i,j$ exchanged to get
\[
 \mu^\tau_i(j)\le\frac{p_i(j)(1+\beta_{ji})}{1-\beta_{ij}\beta_{ji}}\le 2p_i(j).
\]
Consequently $\E_{\mu^\tau} Z_i\le1+2\sum_j \mathsf A_{ij}\le1+2\alpha$. By convexity of $z\mapsto 1/z$,
\begin{equation}\label{prior}
 \mu^\tau_i(a)\ge\frac{p_i(a)}{1+2\alpha},\qquad
 \frac{P_i(x,a)}{\mu^\tau_i(a)}
 \le\begin{cases}
 2R & \text{if $a$ is a free neighbour},\\
 1+2\alpha & \text{otherwise}.
 \end{cases}
\end{equation}
Here and below the same estimates apply after any pinning with the updated probabilities.

\subsection*{The effect of revealing one choice}
Fix a free coordinate $i$ and an option $a$ at $i$. We want to
bound the change in the probability of $X_i=a$ as we reveal the
other free coordinates. Choose a fixed order, placing $a$ last if
it is a free neighbour. Until that step the weight of option $a$
cannot increase, so neither can its normalised probability $p_i(a)$.
The same holds throughout if $a$ is already pinned or denotes abstention.

For each coordinate $j$ about to be revealed, write $\varphi_j(b)$ for the reference probability of $X_i=a$ given the prefix and $X_j=b$. Use $\varphi_j(0)$ as the baseline. If $b$ is already pinned there is no effect outside $j$. We need bounds on the other differences, including effects mediated by free people. In the next lemma $p,\beta,\mathsf A,B$ are taken at the start of this calculation, before exposing the prefix.

\begin{lemma}[Effect of a specified choice]\label{lem:tilt}
For each such pair $(i,a)$ define a vector $v^{ia}$ and bounds $L_{ia;jb}$ by
\begin{align}
 v^{ia}_k&=\mathsf A_{ki}(\1_{\{k=a\}}+2p_i(a)),\notag\\
 L_{ia;jb}
 &=\beta_{bj}\left[\1_{\{b=i\}}(\1_{\{j=a\}}+2p_i(a))
                       +2(Bv^{ia})_b\right].\label{Lmat}
\end{align}
If $b$ is free at the reveal of $j$, then $|\varphi_j(b)-\varphi_j(0)|\le L_{ia;jb}$. In addition,
\begin{align}
 \sum_{j,b} L_{ia;jb}p_j(b)&\le4\alpha p_i(a),\label{rowL}\\
 \sum_a L_{ia;jb}&\le D_{i;jb}:=3\beta_{bj}\big[\1_{\{b=i\}}+2(BA)_{bi}\big],
 &\sum_i D_{i;jb}/a_i&\le4 .\label{colL}
\end{align}
The sum over $a$ includes every option, including abstention.
\end{lemma}
\begin{proof}
Compare $X_j=0$ with $X_j=b$. Relative to the first distribution on the remaining people, the second multiplies the weight by $1+t_{bj}\1_{\{X_b=j\}}$ and renormalises. For any event involving the other free coordinates the resulting difference is
\[
 \frac{t_{bj}z}{1+t_{bj}z}
 \left(\Pr(\text{event}\mid X_j=0,X_b=j)-\Pr(\text{event}\mid X_j=0)\right),
 \qquad z=\Pr(X_b=j\mid X_j=0),
\]
where the common prefix is suppressed. Since $j$ abstains, option $j$ at $b$ has no bonus and $z\le p_b(j)$. The multiplier is at most $\beta_{bj}$.

For $b=i$ the first probability in parentheses is $\1_{\{j=a\}}$ and the second is at most $2p_i(a)$ by the preceding estimates. This accounts for the direct term in \eqref{Lmat}.

For $b\ne i$, conditioning on $X_b=j$ when $j$ abstains has the same effect on the other people as conditioning on $X_b=0$. Thus we need a bound on the change in the probability of $X_i=a$ when $b$ is required to abstain.

Let $U_k$, $k\ne i$, be the supremum of this change in absolute value over further pinnings leaving $i,k$ free, with $a$ either still free or pinned to abstain if it was initially free. This family contains all the prefixes just used, including additional abstentions. Put $U_i=0$. Average over the value at $k$ to compare the probability before pinning with that given $X_k=0$. Only choices of a free neighbour $b$ contribute, each with probability at most $2p_k(b)$. The direct and indirect bounds give
\[
 U_k\le 2\mathsf A_{ki}(\1_{\{k=a\}}+2p_i(a))+2\sum_b \mathsf A_{kb}U_b .
\]
This also holds at $i$ by non-negativity. Hence $U\le2Bv^{ia}$. This proves \eqref{Lmat}.

Since $\mathsf A_{ai}\le\alpha p_i(a)$ and $\sum_k \mathsf A_{ki}\le\alpha$, we have $\|v^{ia}\|_1\le3\alpha p_i(a)$. Sum \eqref{Lmat} against $p_j(b)$. The result is at most
$\|v^{ia}\|_1+2\alpha\|Bv^{ia}\|_1\le 3\alpha p_i(a)/(1-2\alpha)$.
Summing \eqref{Lmat} over $a$ uses $\sum_a v^{ia}_k\le3 \mathsf A_{ki}$ and gives the first bound in \eqref{colL}. Finally \eqref{anorm} gives
\[
 \sum_i D_{i;jb}/a_i
 \le 3\beta_{bj}\left(\frac{1}{a_b}+\frac{2}{1-2\alpha}\right)
 \le \frac{3}{1-2\alpha}\le 4 .
\]
\end{proof}

\subsection*{Controlling the error after resampling}
Use singleton cells. For an additional revealed set $F$, the cell $(i,a)$ is active precisely when $i$ and its neighbour $a$ are both still free. Write $m_{ia}$ for the maximum in Section~\ref{sec:local} for such cells. The following estimate is uniform even when a different initial set is chosen for each pair $(i,a)$.

\begin{proposition}\label{prop:comparison}
Put $r_i(F)=\sum_a r_{ia}(F)$. Under~\eqref{smallalpha}, for
every distribution $\nu$ with
$\operatorname{supp}(\nu)\subseteq\operatorname{supp}(\mu^\tau)$,
\begin{equation}\label{smallm}
 \sum_{i,a\ {\rm active\ initially}}m_{ia}\le 3\sum_i e_i .
\end{equation}
For any $F$ excluding $i$,
\begin{equation}\label{output}
 r_{ia}(F)\le 4\sum_{j,b}L_{ia;jb}m_{jb}\quad\text{if $a$ is active},\qquad
 r_i(F)\le8\sum_{j,b}D_{i;jb}m_{jb}.
\end{equation}
The matrices on the right are those before revealing $F$. Only pairs $j,b$ still free at $F$ need be summed.
\end{proposition}
\begin{proof}
Choose the inner orders from $i,a,F$ independently of the values, using one common order for all inactive options at $i$. Fix the values at $F$ and use primes for the updated probabilities and matrices. For each option $a$, run the inner reveal order of Lemma~\ref{lem:tilt} in this conditional problem. Every nonzero input compares a still-free $j$ choosing a still-free $b$. Its current reference probability is at most $2p'_j(b)$. Also $\pi_i^F(a)\ge p'_i(a)/2$. Thus the test of Lemma~\ref{lem:response} uses
\[
 W\le2\sum_{j,b}L'_{ia;jb}p'_j(b)\le 8\alpha p'_i(a),
 \qquad w=16\alpha.
\]
In particular $2+16w\le4$.

For an active output, $p'_i(a)\le p_i(a)$ and $\beta',\mathsf A',B'$ are entrywise bounded by the original matrices on the remaining indices. Hence $L'_{ia;jb}\le L_{ia;jb}$. Averaging gives the first estimate in \eqref{output}.

For inactive outputs use the \emph{same} inner order for every such option. In the proof of \eqref{transfer} the input discrepancies at a given $j,b$ then use precisely the same revealed set $J$ and values. Thus before averaging over $X_F$ their common coefficient is at most
\[
 \sum_{a\ {\rm inactive}} L'_{ia;jb}\le D'_{i;jb}\le D_{i;jb}.
\]
This step matters because the weight of choosing a person can increase when that person is pinned. Averaging now bounds the inactive part by $4\sum_{j,b}D_{i;jb}m_{jb}$. Summing the active bounds separately gives at most the same quantity. This proves the second estimate in \eqref{output}, with a factor of eight.

Thus we may take $H_{i;(j,b)}=D_{i;jb}$ in~\eqref{coltest}. Using the common upper bound $w=1/8\ge16\alpha$, the transfer matrix in Section~\ref{sec:test} is $T=4L$ on initially active indices. Each column sums to at most $16\alpha$ by \eqref{colL}. Thus $2T$ has column sums at most $1/4$, and $\sum m_{ia}\le 2(1-32\alpha)^{-1}\sum e_i\le3\sum e_i$. This proves \eqref{smallm}.
\end{proof}

\subsection{Checking entropic independence and the main theorem}\label{choiceei}
We verify the same hypotheses of Theorem~\ref{master} for mutual preferences as for colourings. We begin with entropic independence.

\begin{lemma}\label{choiceEI}
For $\alpha\le1/128$, entropic independence \eqref{eq:ei} holds under every feasible pinning with $A=4+288\alpha$.
\end{lemma}
\begin{proof}
Fix a feasible pinning $\tau$ and an admissible distribution $\nu$.
Choose a uniformly random order of the free coordinates. Write $F_i$
for the coordinates preceding $i$ and put
\[
 u_{ia}=\E_{\nu_{F_i}}\dd(\nu_i^{F_i}(a),\pi_i^{F_i}(a)),
 \qquad q_i(a)=\E_{\nu_{F_i}}\pi_i^{F_i}(a).
\]
Here $q_i$ averages the reference marginal given the preceding coordinates only. At any fixed order $\sum_{i,a}u_{ia}=D$, and $\dd(\nu_i(a),q_i(a))\le u_{ia}$ by convexity.

For this order count an option $a$ at $i$ if $a$ is initially inactive or if $i$ precedes the free neighbour $a$. For counted options, $q_i(a)\le2p_i(a)\le4\mu^\tau_i(a)$. Telescope only up to $i$ along this common order, starting with no additional pinning. The inputs are exactly the terms at $j$ preceding $i$. The bounds of Lemma~\ref{lem:tilt} apply since $a$ has not been revealed when initially free. We can extend this inner prefix by placing $a$ last when necessary. The proof of Lemma~\ref{lem:response} gives
\[
 h(q_i(a),\mu^\tau_i(a))\le4\sum_{j,b}L_{ia;jb}u_{jb}
\]
because $h\le\dd$ and the same prefix precedes $j$ in every counted comparison that uses it. By the proof of \eqref{scalar} at $s=1$, the remainder is bounded by $(q_i(a)-\mu^\tau_i(a))^2/\mu^\tau_i(a)\le9h(q_i(a),\mu^\tau_i(a))$. Thus the sum of $\dd(\nu_i(a),\mu^\tau_i(a))$ over counted options is at most $(2+144\alpha)D$ by \eqref{colL}. Each option is counted with probability at least half, proving the assertion.
\end{proof}

\begin{corollary}[Mutual preferences]\label{choiceapp}
Under \eqref{smallalpha}, suppose $\alpha R^s$ is bounded for some fixed $s>0$ and $\log(2R)$ grows at most polynomially in $n$. Then \eqref{eq:et} holds uniformly over all pinnings and the original chain mixes in $O(n\log(n/\varepsilon))$ updates. In particular this holds on the complete graph with uniform priors for $1\le R\le n^{1-\delta}$ with any fixed $0<\delta<1$ and all sufficiently large $n$.
\end{corollary}
\begin{proof}
Leave each coordinate free independently with probability $p=1/2$. Use singleton blocks and no exceptional coordinates. Set $\theta=p^A$ and $\gamma=1/2$. For every feasible pinning outside $U$, use the bounds $L$ and $D_{i;jb}$ computed before choosing $U$, restricted to pairs in $U$. Indeed, the entries of $\beta,\mathsf A,B$ cannot increase under pinning and the probabilities of active choices before rewards can only decrease. The residual sum is bounded as in Proposition~\ref{prop:comparison}. Thus the same bounds work when taking the suprema in~\eqref{good} and~\eqref{bad}. We may use $w=1/8$, $T$ with column sums at most $16\alpha$, and $U_0$ with column sums at most $32\alpha$. In \eqref{Gformula} use $K=2R$. Summing rows for any fixed input cell, the resulting column is at most
\[
 1+1/s+\frac{64\alpha\,\Lambda(s,2R)}{1-32\alpha}.
\]
This is bounded by hypothesis and verifies \eqref{columnbudget}, since every $b_j$ vanishes. The support is a product, \eqref{prior} gives the growth bound, and Lemma~\ref{choiceEI} supplies \eqref{eq:ei}. Apply Theorem~\ref{master}. For the complete graph take $\alpha=R/n$ and $s=\delta/2$.
\end{proof}

\paragraph{Why individual choices matter.}
Even if everybody else abstains, switching $j$ from abstention to $i$ raises the probability that $i$ chooses $j$ from $1/n$ to $R/(n+R-1)$. When $R\to\infty$ and $R=o(n)$, the sum of the direct worst-case total variation bounds at $i$ grows at least on the order of $R$. The ratio to the initial marginal can also grow on that scale. In the common test, tracking which option was chosen keeps each column sum of the transfer matrix $T$ of order at most $R/n$. This compensates for the factor $K^s$ in~\eqref{matrix}.
\begin{corollary}[A bound for any order]\label{cor:weighted}
Choose an arbitrary fixed reveal order with predecessor sets $F_i$. Then
\begin{equation}\label{rweight}
 \sum_i\frac{r_i(F_i)}{a_i}\le 96\sum_i e_i.
\end{equation}
In a uniformly random order, for any $s,S>0$,
\begin{equation}\label{weighted}
 \KL{\nu}{\mu^\tau}\le
 \left[1+\frac1{2s}+\frac1S+
 96\alpha\max\{\Lambda(s,2R),\Lambda(S,1+2\alpha)\}\right]\sum_i e_i .
\end{equation}
This holds also after any initial pinning. In particular, as $\alpha\to0$ a uniform bound follows whenever $\log R=O(\log(1/\alpha))$.
\end{corollary}
\begin{proof}
Sum \eqref{output} with weights $1/a_i$ and apply \eqref{colL} and \eqref{smallm}. Use $s$ for an active choice and $S$ otherwise in \eqref{mainbound}, with the two ratio bounds in \eqref{prior}. Each initially active ordered pair is still active at its first coordinate's reveal with probability $1/2$. This yields \eqref{weighted}. For the last assertion choose a sufficiently small fixed $s>0$ and take $S=1$.
\end{proof}
\section{The sharp asymptotic constant for mutual preferences}\label{sec:sharp}

For the original distribution $\mu$, let $\Co$ be the least $C$
such that $\KL{\rho}{\mu}\le C\sum_i e_i$ for every distribution
$\rho$ with $\operatorname{supp}(\rho)\subseteq\operatorname{supp}(\mu)$.
Write $\Ct$ for the largest such optimal constant over all feasible
pinnings $\tau$, including the empty one. For each pinning we
compute the conditional relative entropies using $\mu^\tau$.

\begin{corollary}[Uniform choices on a graph]\label{th:graph}
Consider a sequence of nonempty graphs without isolated vertices. At vertex $i$ give each neighbour and abstention prior probability $1/b_i$, where $b_i=1+\deg(i)$. Use one reward $R\ge1$ on all edges, possibly varying along the sequence. Suppose $R=o(\min_i b_i)$ and put
\[
 \ell_i=\log(b_i/R),\qquad t=\min_{ij\in E}(\ell_i+\ell_j).
\]
Then both $\Co$ and $\Ct$ are asymptotic to
\begin{equation}\label{sharp}
 \boxed{\displaystyle 1+\frac{\log R}{t}.}
\end{equation}
In particular, the formula is uniform in how the degrees vary from vertex to vertex.
\end{corollary}

\begin{proof}
Set $a_i=R/b_i=\exp(-\ell_i)$, $\alpha=\max_i a_i$, and $\ell_{\min}=\min_i\ell_i$. Thus $\ell_{\min}\to\infty$, $t\ge2\ell_{\min}$ and \eqref{smallalpha} holds eventually. We first prove the upper bound for every initial pinning, always using the original $a_i,\ell_i,t$. This convention includes pinnings leaving no active pairs.

\paragraph{Choosing the reveal order.}
Give each free vertex an independent exponential clock of rate $\ell_i$. Reveal the coordinates in increasing order of their clock times. Integrating over the time of the first clock gives
\[
 \Pr(i\text{ precedes }j)=\frac{\ell_i}{\ell_i+\ell_j}.
\]
Use $s_i=(\ell_i-\sqrt{\ell_i})/\log(2R)$ for active options at $i$ and $S=\alpha^{-1/2}$ for all others in \eqref{mainbound}. The expected additional coefficient of $e_{ij}$ for an initially active choice $j$ at $i$ is at most
\[
 \frac{1}{S}+\frac{\ell_i}{(\ell_i+\ell_j)s_i}
 \le \sqrt\alpha+\frac{\log(2R)}{t(1-1/\sqrt{\ell_{\min}})}.
\]
For other options it is at most $1/S$. Including the original coefficient one, this is bounded by $(1+o(1))(1+\log R/t)$. The rates make this bound valid in either direction of every edge.

\paragraph{The error for choices of people already revealed.}
For these options and abstention use \eqref{prior} and \eqref{rweight}. Their total contribution to the last term in \eqref{mainbound} is at most
\[
 96\alpha \Lambda(S,1+2\alpha)\sum_i e_i
 =O(\sqrt\alpha)\sum_i e_i ,
\]
since $(1+2\alpha)^S\le\exp(2\sqrt\alpha)$.

\paragraph{The error for choices of free neighbours.}
This time keep the dependence on the choice $a$ in the first bound of \eqref{output}. Write $\Lambda_i=\Lambda(s_i,2R)$. For each active pair the bound by $L_{ia;jb}$ is deterministic, so averaging over the actual order gives
\begin{align*}
 \E_{\rm ord}\sum_i\Lambda_i\sum_{a\ {\rm active\ at}\ F_i} r_{ia}(F_i)
 &\le 4\sum_{j,b}m_{jb}\sum_{i,a\ {\rm initially\ active}}
 \frac{\ell_i}{\ell_i+\ell_a}\Lambda_i L_{ia;jb}\\
 &\le \frac{16}{t}\max_i(a_i\ell_i\Lambda_i)\sum_{j,b}m_{jb}.
\end{align*}
The second inequality uses \eqref{colL}. Write $x=\ell_i$ and $y=\log(2R)\ge\log 2$. Since $a_i(2R)^{s_i}=\exp(-\sqrt x)$, for $x\ge4$ we have
\[
 a_i\ell_i\Lambda_i=x(1/s_i+3+2s_i)\exp(-\sqrt x)
 \le C(y+x+x^2)\exp(-\sqrt x)
\]
for an absolute $C$. The maximum is $o(1+\log R)$ as $\ell_{\min}\to\infty$. By \eqref{smallm} this error is $o(1+\log R/t)\sum_i e_i$, even for very different degrees. This proves the desired upper bound.

\paragraph{A matching lower bound on the original distribution.}
Take an edge $ij$ attaining $t$ and let $\rho$ be $\mu$ conditioned on the event $E_{ij}=\{X_i=j,X_j=i\}$. We have $\mu_i(j)\le2/b_i$ and $P_j(x,i)\le R/b_j$. Therefore
\[
 \KL{\rho}{\mu}=\log\frac1{\mu(E_{ij})}
 \ge\log\frac{b_i b_j}{2R}=t+\log R-\log2.
\]
All local costs except $e_i,e_j$ vanish. Write $N_i$ for the number of neighbours choosing $i$. Under $\rho$ one of them is $j$, and each $k\ne j$ adjacent to $i$ chooses $i$ with probability at most $1/b_k$ because $i$ is already choosing $j$. With $b_{\min}=\min_k b_k$ we obtain
\begin{align*}
 e_i&=\E_\rho\log\frac{b_i+(R-1)N_i}{R}\\
 &\le\log\left(\frac{b_i}{R}+1+\frac{b_i}{b_{\min}}\right)
 \le\ell_i+\log(1+2\alpha).
\end{align*}
The same bound holds at $j$. Thus $\Co\ge (t+\log R-\log2)/(t+2\log(1+2\alpha))$. Since $\Co\le\Ct$, the proof is complete.
\end{proof}

\subsection*{The complete graph and the boundary of uniform tensorisation}
For the complete graph, $b_i=n$ and $t=2\log(n/R)$. For $R=n^\gamma$ with fixed $0\le\gamma<1$, Corollary~\ref{th:graph} gives
\[
 \lim_{n\to\infty}\Co=\lim_{n\to\infty}\Ct
 =1+\frac{\gamma}{2(1-\gamma)}.
\]
\begin{center}
\begin{tabular}{lccccc}
\hline
Reward $R$ & $1$ & $n^{1/3}$ & $n^{1/2}$ & $n^{2/3}$ & $n^{3/4}$\\
\hline
Limiting constant & $1$ & $5/4$ & $3/2$ & $2$ & $5/2$\\
\hline
\end{tabular}
\end{center}
For example $R=n/\log n$ still satisfies $R=o(n)$, but the optimal constant is now asymptotic to $\log n/(2\log\log n)$.

\begin{corollary}[When a uniform constant exists]\label{cor:threshold}
For any sequence $R_n\ge1$ on the complete graph, the unpinned constants stay bounded if and only if there exists a fixed $\delta>0$ such that $R_n\le n^{1-\delta}$ eventually. The same equivalence holds for the worst constants over pinnings.
\end{corollary}
\begin{proof}
Sufficiency follows from the preceding formula for $R=o(n)$. The finitely many earlier systems have finite constants by comparison with the uniform product distribution on the support product (see Section~\ref{sec:delete}).

For necessity use the same event $E_{ij}$, now with any $R\ge1$. Symmetry gives $\mu(E_{ij})\le\mu_i(j)\le1/(n-1)$. The expected number of people choosing $i$ given the event is at most two. Consequently
\begin{equation}\label{lower}
 \Co\ge\frac{\log(n-1)}{2\log(2+n/R)} .
\end{equation}
If $\Co\le C$ then $R\le n/((n-1)^{1/(2C)}-2)$ once the denominator is positive. A fixed $\delta$, for example $1/(4C)$ for $C\ge1$, suffices eventually.
\end{proof}

\section{What does vertex deletion certify?}\label{sec:delete}
We study the two inequalities underlying Shao and Shi's \href{\ssroot/optimal-coloring/Optimal/Step.lean}{\texttt{Optimal.pinnedAT\_step}, lines 83--111} at commit \texttt{1d16bbf}. We abstract the inequalities to finite distributions. Their step is for uniform colourings. Our examples test the extension of that step, and do not contradict their theorems.

A node of the deletion argument corresponds to a feasible pinning
$\tau$. Let $U$ be the set of free coordinates at this node and
write $k=|U|$. The comparison distribution $\nu$ can be any
distribution with $\operatorname{supp}(\nu)\subseteq
\operatorname{supp}(\mu^\tau)$.
Fix the terminal size $m$ in advance. We seek non-negative
coefficients $C_j$ such that $D\le\sum_{j\in U}C_j e_j$,
where $D=\KL{\nu}{\mu^\tau}$. The bound must hold at all
terminal nodes. At each node with $k>m$, choose $r_i\ge0$
with $P=\sum_{i\in U}r_i>1$. The coefficients may depend on
$\tau$ but must be independent of $\nu$. Require
\begin{equation}\label{delproj}
 \sum_{i\in U}r_i M_i\le D\qquad\text{for every admissible }\nu.
\end{equation}
Write $C_j^{i,a}$ for the child cost after revealing $X_i=a$. The usual sufficient coefficient condition, using $C_j^i\ge C_j^{i,a}$ for every feasible value $a$, is
\begin{equation}\label{deldrop}
 \sum_{i\ne j}r_i C_j^i\le (P-1)C_j\qquad(j\in U).
\end{equation}
We also test the more flexible condition
\begin{equation}\label{delavg}
 \sum_i r_i\,\E_{\nu_i}\sum_{j\ne i}C_j^{i,X_i}e_j^{i,X_i}
 \le (P-1)\sum_j C_j e_j\qquad\text{for every admissible }\nu.
\end{equation}
Here $e_j^{i,a}$ is the expected conditional relative entropy at $j$ for $\nu_i(a)>0$ after conditioning both $\nu$ and $\mu^\tau$ on $X_i=a$. Since $\E_{\nu_i} e_j^{i,X_i}=e_j$, \eqref{deldrop} implies \eqref{delavg}. To see sufficiency, the chain rule~\eqref{eq:chain-rule} and induction bound $D-M_i$ by the expected child bound. Sum with weights $r_i$. The projection \eqref{delproj} lower bounds the resulting left side by $(P-1)D$. Now use \eqref{delavg} and divide by $P-1$.

\paragraph{A lower bound for either version.}
At each level choose a common next value such that the point mass on the corresponding constant configuration is feasible and has equal positive local costs. These costs are unchanged at the remaining free coordinates in every selected child. Write $A_k$ for the infimum of the average coefficient over nodes reachable by these choices at level $k$. Assume $A_m\ge1$, as holds in our full-support examples by choosing $\nu$ with density depending only on one nonconstant coordinate. The point-mass test of \eqref{delavg} at a parent gives
\[
 (P-1)\sum_{j\in U} C_j
 \ge\sum_i r_i\sum_{j\ne i}C_j^{i,a}\ge P(k-1)A_{k-1}.
\]
The same proof works if every free coordinate has its own prescribed value, with equal positive costs. Since $r_i\le1$ by a single-coordinate test of \eqref{delproj}, $P\le k$ in the examples. The logarithmic increment at each node satisfies
\begin{equation}\label{delratio}
 \log\frac{k^{-1}\sum_j C_j}{A_{k-1}}
 \ \ge\ \log\frac{1-1/k}{1-1/P}
 \ \ge\ \frac1P-\frac1k .
\end{equation}
A uniform bound at that size survives taking the infimum. The projection and cost inequalities can be tested with different comparison distributions because the same coefficients must pass both. This argument leaves open proofs using weights that depend on $\nu$, combining the two inequalities before bounding their errors, regrouping coordinates, or stopping on a larger structured class.

\paragraph{A useful comparison with independent coordinates.}\label{densitycomparison}
Suppose $\mu^\tau$ has density between $a>0$ and $b$ relative
to a product distribution. Its tensorisation constant is at most $b/a$.
Indeed, for $f\ge0$ the entropy functional under a distribution $\xi$
equals $\inf_{c>0}\E_\xi \dd(f,c)$. For the expected conditional
entropy at $i$, we minimise over positive functions of $X_{-i}$.
Both quantities therefore satisfy the same density bounds.
The product distribution has constant $1$ by the chain rule~\eqref{eq:chain-rule} and convexity. Apply these comparisons
to $f=\nu/\mu^\tau$. More generally, comparison with any distribution
satisfying~\eqref{eq:et} with constant $C$ gives the bound $Cb/a$.
\subsection{The original model of mutual preferences}\label{sec:fixedcertificate}

On the complete graph each person has $n$ equally weighted options before rewards, including abstention. A reciprocated choice has weight $R\ge1$. We distinguish the best bound obtainable from the specified deletion inequalities from the optimal entropy tensorisation constant. Write $B_{n,m}(R)$ for the infimum, over certificates using \eqref{delproj} and \eqref{deldrop} down to $m$ free coordinates, of the largest coefficient at the root. Terminal bounds must hold for all corresponding pinnings. The same conclusions below hold for \eqref{delavg}, since the lower bound uses the point-mass test and the constructed upper bound satisfies \eqref{deldrop}.

\begin{proposition}\label{prop:fixedcertificate}
Fix a terminal size $m\ge1$. For $\log R=o(\sqrt{\log n})$,
\[
 B_{n,m}(R)=(1+o(1))\sqrt R .
\]
In particular the limit for fixed $R$ is $\sqrt R$. For $R=n^\gamma$ with fixed $0<\gamma<1$, the lower bound
\[
 B_{n,m}(R)\ge (1-o(1))\left(\frac{n+1}{m+1}\right)^{\gamma/(2-\gamma)}
\]
holds even for varying $1\le m<n$. For fixed $m$, a sequence of rewards admits bounded certificates as $n$ grows if and only if the rewards stay bounded.
\end{proposition}

\begin{proof}
Put $L=\log n$ and $\alpha=R/n$. Initially assume $\alpha\le1/128$. For each feasible pinning $\tau$, let $p_i$ denote the updated probabilities before rewards, as in Section~\ref{sec:model}. We have
\begin{equation}\label{fcprior}
 (1+2\alpha)^{-1}p_i(a)\le\mu^\tau_i(a)\le(1+2\alpha)p_i(a).
\end{equation}
The lower bound is \eqref{prior}. If $a$ is a free neighbour of $i$, the full conditional formula gives
$\mu^\tau_i(a)\le p_i(a)(1+(R-1)\mu^\tau_a(i))$.
Here $\mu^\tau_a(i)\le2p_a(i)\le2/n$ by the two marginal inequalities preceding \eqref{prior}. For any other option the conditional probability is at most $p_i(a)$.

\paragraph{Lower bound from a single reciprocated choice.}
Pin everyone outside the free set to abstain. For any two distinct free people $i,j$, every prior is still uniform. Pinning $X_i=j$ next changes the prior at $j$ for option $i$ to $R/(n+R-1)$. Applying \eqref{fcprior} twice gives
\[
 \mu^\tau(X_i=j,X_j=i)\ge
 \frac{R}{n(n+R-1)(1+2\alpha)^2}
 \ge \frac{R}{n^2(1+2\alpha)^3}.
\]
Let $\nu$ be $\mu^\tau$ conditioned on $X_i=j$ and $X_j=i$. With $x=\log(1+2\alpha)$, each of $M_i,M_j$ is at least $L-x$, and $D\le2L-\log R+3x$. Thus \eqref{delproj} gives
\[
 r_i+r_j\le\frac{2L-\log R+3x}{L-x}
 =\frac{2}{1+b_n},\qquad
 b_n=\frac{\log R-5x}{2L-\log R+3x}.
\]
At size $k>m$, summing over all pairs gives $P=\sum_i r_i\le k/(1+b_n)$. The configuration in which everyone abstains has local cost $\log n$ at every free coordinate. Along these restrictions the average-cost argument \eqref{delavg}--\eqref{delratio} yields
\begin{equation}\label{fclower}
 \log B_{n,m}(R)\ge b_n\sum_{k=m+1}^n\frac1k .
\end{equation}
Indeed the logarithmic increment is at least $1/P-1/k\ge b_n/k$, and $A_m\ge1$. For fixed $m$ and $\log R=o(\sqrt L)$ the right side is $\tfrac12\log R+o(1)$. For $R=n^\gamma$ we have $b_n=\gamma/(2-\gamma)+O_\gamma(\alpha/L)$, and the harmonic sum is at least $\log((n+1)/(m+1))$. This proves the two lower bounds.

\paragraph{An upper bound on marginal divergence under every pinning.}
Suppose now that $w=1+\log R=o(\sqrt L)$. We will prove, uniformly over feasible pinnings $\tau$ and admissible distributions $\nu$,
\begin{equation}\label{fcEI}
 M:=\sum_i M_i\le (1+\varepsilon_n)D,\qquad
 \varepsilon_n=\frac{\log R}{2L}
      +O\left(\frac{(w+\log L)^2}{L^2}\right).
\end{equation}
Fix an order of the free coordinates. Write $X_{<i}$ for the
values preceding $i$. As in Section~\ref{sec:local}, let
$\nu_i^{<i}$ and $\pi_i^{<i}$ denote the conditional distributions
of $X_i$ given $X_{<i}$ under $\nu$ and $\mu^\tau$, respectively.
We average over the values of the preceding coordinates under $\nu$.
\[
 q_i=\E_\nu\pi_i^{<i},\qquad
 z_{jb}=\E_\nu|\nu_j^{<j}(b)-\pi_j^{<j}(b)|.
\]
Joint convexity, Pinsker's inequality~\eqref{eq:pinsker} and the chain rule~\eqref{eq:chain-rule} give
\begin{equation}\label{fcchain}
 \sum_i\KL{\nu_i}{q_i}\le D,\qquad
 \sum_{j,b}z_{jb}^2\le
 \sum_j\E_\nu\|\nu_j^{<j}-\pi_j^{<j}\|_1^2\le2D .
\end{equation}

\paragraph{A bound on prefix errors.}
Every conditional probability of any one option is between $1/(Rn)$ and $R/n$, since the $n$ weights in a full update are in $\{1,R\}$. Fix the event $X_i=a$. Let $U$ be the largest absolute change in its probability caused by requiring another free person to abstain, over all further pinnings leaving $i$ and that person free. Take $U=0$ if no such person exists.

Given any such prefix before $j$, put $\varphi_j(b)=\Pr_{\mu^\tau}(X_i=a\mid X_{<j},X_j=b)$ for $j<i$ in the order. The following comparison also works with any other pinning that leaves $i,j$ free. Changing $j$ from abstention to choosing a free $b$ multiplies the remaining weights by $1+(R-1)\1_{\{X_b=j\}}$. With $j$ abstaining, the probability of $X_b=j$ is at most $1/n$. The change in the probability of $X_i=a$ is therefore at most $\alpha$ times its absolute change on additionally conditioning on $X_b=j$. If $b=i$, the latter change is at most $\1_{\{a=j\}}+\alpha$. If $b\ne i$, choosing the abstaining $j$ has the same effect on the other free people as abstaining, so the latter change is at most $U$. A choice of a pinned person has no effect on anyone else. Averaging over the choice of $j$, which chooses $i$ with probability at most $\alpha$, gives
\[
 U\le\alpha^2(1+\alpha)+\alpha U,\qquad U\le3\alpha^2 .
\]
It follows that
\[
 |\varphi_j(b)-\varphi_j(0)|\le
 T_{ia,jb}:=\alpha\1_{\{b=i\}}(\1_{\{a=j\}}+\alpha)+3\alpha^3 .
\]
Set entries with $j$ not preceding $i$ to zero. Both the row sums and the column sums of $T$ are at most $\alpha+n\alpha^2+3n^2\alpha^3\le5R^3/n$.

Telescope the probability of $X_i=a$ under $\mu^\tau$ over the successive reveals before $i$, and average under $\nu$. Subtracting $\varphi_j(0)$ at each step gives
\[
 q_i(a)-\mu^\tau_i(a)=\sum_{j<i}\E_\nu\sum_b
 \big(\nu_j^{<j}(b)-\pi_j^{<j}(b)\big)\big(\varphi_j(b)-\varphi_j(0)\big).
\]
Thus $|q-\mu^\tau_{\rm marg}|\le Tz$ entrywise, where $\mu^\tau_{\rm marg}$ denotes the vector of all single-coordinate marginal probabilities. The Euclidean operator norm of $T$ is at most $5R^3/n$ by its row and column bounds. Using \eqref{fcchain}, we obtain
\begin{equation}\label{fcerror}
 \sum_{i,a} h(q_i(a),\mu^\tau_i(a))
 \le Rn\sum_{i,a}(q_i(a)-\mu^\tau_i(a))^2
 \le \frac{50R^7}{n}D .
\end{equation}

\paragraph{Averaging over the order.}
Let $\mathcal P$ be the ordered pairs $(i,a)$ for which $a$ was free at the start and precedes $i$. Only these choices can have their prior weight increased by the prefix. The normalising sum of prior weights can only increase, so \eqref{fcprior} gives, with $K=(1+2\alpha)^2$,
\[
 \frac{q_i(a)}{\mu^\tau_i(a)}\le
 \begin{cases}
 RK & (i,a)\in\mathcal P,\\
 K & (i,a)\notin\mathcal P.
 \end{cases}
\]
Use \eqref{scalar} with $u=\nu_i(a)$, $q=q_i(a)$, $v=\mu^\tau_i(a)$ and respective parameters
\[
 s=\frac{L-8w-5\log L}{\log(RK)+1/L},
 \qquad S=L^2 .
\]
For all sufficiently large $n$, $1\le s\le L^2$, $(RK)^s\le n\exp(-8w)L^{-5}$ and $K^S=1+o(1)$. Consequently \eqref{fcerror} bounds the summed $\Lambda h$ terms by $O(D/L^3)$. Using \eqref{fcchain} for the terms with coefficient one and for the $1/S$ terms gives
\[
 M\le (1+O(L^{-2}))D
 +\frac1s\sum_{(i,a)\in\mathcal P}\dd(\nu_i(a),q_i(a)).
\]
To remove the dependence of the summands on the order, apply \eqref{scalar} once more, interchanging $q_i(a)$ and $\mu^\tau_i(a)$. The ratio $\mu^\tau_i(a)/q_i(a)$ is at most $R^2$ by the full conditional bounds. With $s'=L/(8w)$ we have $(R^2)^{s'}\le n^{1/4}$. By \eqref{fcerror},
\[
 \sum_{(i,a)\in\mathcal P}\dd(\nu_i(a),q_i(a))
 \le (1+8w/L)\sum_{(i,a)\in\mathcal P}\dd(\nu_i(a),\mu^\tau_i(a))
       +o(D/L^2).
\]
In a uniform order each pair of initially free people occurs in $\mathcal P$ in the specified direction with probability $1/2$. All other terms are absent. The last sum of scalar divergences therefore has expectation at most $M/2$. Since
\[
 \frac1s=\frac{\log R}{L}+O\left(\frac{(w+\log L)^2}{L^2}\right),
\]
moving the resulting multiple of $M$ to the left proves \eqref{fcEI}.

\paragraph{A certificate attaining the bound.}
Choose $\varepsilon_n\ge0$ as in \eqref{fcEI}. At every size $k\ge2$ use $r_i=1/(1+\varepsilon_n)$ and the same cost $C_k$ at every free coordinate, with
\[
 C_1=1,\qquad
 C_k=\frac{k-1}{k-1-\varepsilon_n}C_{k-1}.
\]
For large $n$ we have $\varepsilon_n<1/2$, so $P>1$. Equation \eqref{fcEI} gives \eqref{delproj}, and direct substitution gives equality in \eqref{deldrop}. Induction from one free coordinate supplies a valid terminal estimate at $m$. Finally
\[
 \log C_n=\sum_{j=1}^{n-1}-\log(1-\varepsilon_n/j)
 =\varepsilon_n(L+O(1))+O(\varepsilon_n^2)
 =\tfrac12\log R+o(1).
\]
Together with \eqref{fclower} this proves the asserted asymptotic.

For fixed $m$, bounded rewards therefore admit bounded certificates for all sufficiently large $n$. Conversely, bounded certificates imply bounded tensorisation constants. Corollary~\ref{cor:threshold} then gives $R\le n^{1-\delta}$ eventually for some fixed $\delta>0$. In this range $\alpha\to0$ and \eqref{fclower} implies that $\log B_{n,m}(R)$ diverges along any subsequence on which $R\to\infty$. Hence the rewards must be bounded.
\end{proof}
\subsection{A binary majority bonus}

Give each of $n$ voters a sign $X_i\in\{-1,+1\}$. A non-negative total vote earns a single bonus of two, with ties counted in favour of the positive sign. The distribution is
\[
 \mu(x)\ \propto\ 1+\1_{\{\sum_i x_i\ge0\}}.
\]
Both the alphabet and the ratio between the largest and smallest weights are independent of $n$.

\begin{proposition}\label{majoritybonus}
The majority distribution has entropy tensorisation constant at most two after every pinning. For any fixed terminal size $m\ge1$, the average initial coefficient in a deletion proof satisfying \eqref{delproj} and either \eqref{deldrop} or \eqref{delavg} is $\Omega_m(n^{1/8})$. The projection and cost inequalities must use the same weights $r_i$ at a given node for every admissible $\nu$.
\end{proposition}

\begin{proof}
Under every pinning the density relative to the uniform product distribution on the remaining signs has maximum-to-minimum ratio at most two. The comparison on page~\pageref{densitycomparison} gives the stated tensorisation bound.

\paragraph{A sequence of revealed signs.}
At a node with $k$ free voters let $s_k$ be the sum of the pinned signs. We prescribe the next sign $b_k$ independently of which voter is revealed. Put $k_0=\lfloor n/2\rfloor$. For large $n$ we can choose the first $n-k_0$ signs so that $s_{k_0}$ is an integer of the required parity within one of $-\sqrt{k_0}$. From then on we maintain
\[
 |s_k+\sqrt{k}|\le1.
\]
Indeed $|s_k+\sqrt{k-1}|\le 1+\sqrt{k}-\sqrt{k-1}\le2$, so one of the choices $s_{k-1}=s_k\pm1$ has the desired property. All these pinnings have positive probability.

\paragraph{What the projection forces.}
Let $\tau$ denote the pinning at this node. Let $T$ be the sum of the $k$ free signs and $P=\sum_i r_i$ over the free coordinates. Apply \eqref{delproj} to the distribution $\nu$ with density $1+u(T-\E_{\mu^\tau} T)$ relative to $\mu^\tau$ for small $u$. Divide by $u^2/2$ and let $u$ tend to zero. The second-order expansion of relative entropy gives
\[
 \sum_i r_i\Var_{\mu^\tau}(\E_{\mu^\tau}[T\mid X_i])\le\Var_{\mu^\tau} T .
\]
By exchangeability $\operatorname{Cov}_{\mu^\tau}(T,X_i)=\Var_{\mu^\tau}(T)/k$. Every function of a binary sign is affine in that sign, hence
\[
 \Var_{\mu^\tau}(\E_{\mu^\tau}[T\mid X_i])
 =\frac{(\Var_{\mu^\tau} T)^2}{k^2\Var_{\mu^\tau} X_i},
 \qquad P\le\frac{k^2}{\Var_{\mu^\tau} T}.
\]
We also have $P\le k$ at every level, since testing \eqref{delproj} with a nonconstant density depending only on $X_i$ gives $r_i\le1$.

\paragraph{The effect of the bonus.}
Under the uniform product distribution, $Z_k=T/\sqrt{k}$ converges in distribution to a standard normal random variable. At each prescribed node, $\mu^\tau$ reweights this product distribution by $1+\1_{\{Z_k\ge -s_k/\sqrt{k}\}}$. For $k\le k_0$ the threshold lies within $1/\sqrt{k}$ of one. Thus the first two moments of $Z_k$ converge to those of a standard normal reweighted by $1+\1_{\{Z\ge1\}}$. This holds along every sequence of such nodes as $k$ tends to infinity, since the normal has no atom at one and the product fourth moment is $3-2/k$.

Let $\phi$ denote the standard normal density and $Q=\int_1^\infty\phi(z)\,dz$. Integration gives
$\int_1^\infty z\phi(z)\,dz=\phi(1)$ and
$\int_1^\infty z^2\phi(z)\,dz=Q+\phi(1)$. The limiting expectation and second moment are therefore $h$ and $1+h$, where $h=\phi(1)/(1+Q)$. Since $0.16<h<0.25$, the limiting variance $1+h-h^2$ exceeds $1+1/8$. There is an absolute $k_*$ such that
\[
 \Var_{\mu^\tau} T\ge (1+1/8)k,\qquad
 \frac1P-\frac1k\ge\frac{1}{8k}
 \quad\text{for } k_*\le k\le k_0 .
\]

\paragraph{Why averaging over the revealed sign still incurs the loss.}
At each node test the cost inequality with the point mass on the configuration in which every free voter has the prescribed next sign $b_k$. By exchangeability the local costs are equal and positive. Revealing any one voter gives $b_k$ with certainty under this point mass and leaves each other local cost unchanged, because the values of all other coordinates stay fixed. Thus the averaged inequality \eqref{delavg} gives the same summed bound as \eqref{deldrop} on these children. The point mass and the small perturbation used in the projection test may differ because the coefficients are fixed before choosing $\nu$.

Take $A_k$ to be the infimum of the average coefficient over nodes reached by the prescribed signs in all possible deletion orders. Each selected child belongs to the next such family. By \eqref{delratio}, the logarithmic increment is at least $1/(8k)$ for $\max\{m+1,k_*\}\le k\le k_0$ and non-negative at the other levels. Starting from $A_m\ge1$ we obtain
\[
 \log A_n\ge\frac18\sum_{k=\max\{m+1,k_*\}}^{\lfloor n/2\rfloor}\frac1k
 =\frac18\log n-O_m(1).
\]
This proves the lower bound.
\end{proof}

The example uses a single global interaction. It demonstrates a limitation of the two separate inequalities in the deletion proof, even when direct comparison with a product distribution suffices for tensorisation.
\subsection{A fixed pair reward with several choices per person}\label{sec:dyad}
Here the model changes. Each person may choose \emph{any subset} of the other people. The variable $X_i=(X_{ij}:j\ne i)$ is the row of choices made by person $i$. Each directed bit is zero or one. Each reciprocal pair gets reward two, exactly once. Thus
\[
 \mu(x)\propto\prod_{i<j}2^{x_{ij}x_{ji}}.
\]
Each coordinate is the entire row of choices of one person.
An update chooses a person uniformly and resamples that row.
The $n$ coordinates comprise $n(n-1)$ bits, so each coordinate
has $2^{n-1}$ possible values.

\begin{proposition}\label{dyad}
After any row pinning, entropy tensorises over the free rows with constant at most two. On the complete graph, a proof satisfying \eqref{delproj} and either \eqref{deldrop} or \eqref{delavg} requires an average root coefficient at least $((n+1)/(m+1))^{1/6}$.
\end{proposition}
\begin{proof}
The reference distribution factors over unordered pairs. A free pair has probabilities $(1,1,1,2)/5$ in the order $00,01,10,11$. A pair with a pinned endpoint is just a one-bit factor. By comparison with independent bits, each factor has entropy constant at most two.

Expand the joint divergence by revealing the independent factors in a fixed order. Apply the bound for each factor to the conditional distribution under $\nu$ given the preceding factors. For the cost of $X_{ij}$ this conditions on earlier factors and its mate $X_{ji}$ if free. Add all the remaining bits outside row $i$ to that conditioning. Under $\mu^\tau$, the conditional distribution of $X_{ij}$ depends only on its mate, so by convexity this can only increase the expected cost. Within row $i$ the terms now sum exactly to $e_i$ by the chain rule~\eqref{eq:chain-rule} in the inherited order. This proves the bound, including after any pinning.

For the lower bound, leave all previously deleted rows pinned to zero. For a free pair $i,j$, let $Y,Z$ be the centred, variance-one versions of $X_{ij},X_{ji}$. Each raw bit has probability $3/5$ of being one and their joint probability is $2/5$. Their correlation is $\xi=1/6$. Use density $1+u(Y+Z)$ for small $u$ in \eqref{delproj}. After division by $u^2/2$ the joint divergence tends to $2(1+\xi)$, while the two row divergences tend to $(1+\xi)^2$ each by binary regression. Thus $r_i+r_j\le2/(1+\xi)$. Summing over pairs gives $P\le k/(1+\xi)$. The point mass on all-zero rows has equal local costs $(n-1)\log2$. Apply \eqref{delratio} and sum $1/(6k)$ over $k=m+1,\ldots,n$.
\end{proof}
The entropy bound gives $O(n\log(n/\varepsilon))$ row updates by entropy contraction since the initial divergence is at most $\binom n2\log 5$. Each direct update samples $n-1$ bits. The example compares proofs for the specified rows. Regrouping the variables into independent pairs removes the obstruction.

\paragraph{Reducing the size of each alphabet.}
For large $n$ arrange the people on a cycle. Give each person an edge to the $h=\lfloor (\log_2 n)/2\rfloor$ nearest people in each direction. Use the same model only on these edges. This graph is connected and $2h$-regular, so there are $2^{2h}\le n$ possible choices per person. The entropy upper bound is unchanged. At every node with deleted rows fixed to zero, the all-zero point mass has equal local costs $2h\log 2$ at the remaining free coordinates. Thus~\eqref{delratio} applies to either cost inequality.

The free vertices with $r_i>6/7$ form an independent set by the pair test. The cyclic gaps between such vertices are at least $h+1$, so there are at most $s=\lfloor n/(h+1)\rfloor$ of them. Thus $P\le(6k+s)/7$. For $k>s$,
\[
 \frac1P-\frac1k\ge\frac{k-s}{k(6k+s)}
 \ge\frac1{6k}-\frac{7s}{36k^2}.
\]
For fixed $m$, summation from $s+1$ to $n$ gives a loss of order at least $(\log n)^{1/6}$, even with the averaged cost inequality~\eqref{delavg}.

\section{Interpretation and open questions}
The common criterion uses conditional distributions after pinnings. The two ways of verifying it exploit different features of those distributions. For colourings we use bounded total direct influence to select small regular blocks and control the combined effect of exceptional vertices. In mutual preferences, a person can choose at most one recipient. Tracking that recipient controls the column sums even when the sum of separately maximised pairwise influences grows.

\paragraph{What the separations establish.}
For a fixed reward in the original one-choice model the deletion recurrence gives a bounded coefficient. For a growing reward the same recurrence can lose a diverging factor. The fixed-bonus examples show that growth of the interaction weight is unnecessary in other systems. Both have more elementary entropy proofs. Neither establishes that random restrictions are the only way to avoid the loss.

\paragraph{What remains open.}
One open question is whether we can obtain a separation combining a bounded alphabet, fixed pairwise interactions, a connected interaction graph after restriction, and an essential use of the general influence criterion in the upper bound. Another is to determine whether a deletion proof that combines its projection and cost estimates can match the sharp entropy constant for single choices.

\paragraph{Sources and verification.}
This draft uses the exact weighted projection statement in \href{\ssroot/optimal-coloring/Optimal/Field/Projected.lean}{\texttt{Optimal.Field.projected}} and compares with \href{\ssroot/optimal-coloring/Optimal/Step.lean}{\texttt{Optimal.pinnedAT\_step}}. Both are linked at the same commit as the \href{\ssroot/paper/v3.pdf}{Shao--Shi v3 announcement}. Their formal development does not certify the arguments in this manuscript. The averaged chain rule~\eqref{eq:chain-rule} has a precedent in \href{https://arxiv.org/pdf/1507.02803\#page=9}{Marton, proof of Theorem~1}. See also \href{https://arxiv.org/pdf/2106.04105}{Anari et al., Theorem~5} on entropic independence and \href{https://arxiv.org/pdf/2011.02075}{Chen, Liu and Vigoda, Lemmas 2.3 and 2.5} on random blocks and entropy. A full literature and priority assessment remains separate.

\appendix
\input{Appendix}
\newcommand{\etalchar}[1]{$^{#1}$}

\end{document}

%% file: RelatedWork.tex
One sufficient condition is \emph{approximate entropy
tensorisation}. To understand why, we will compare the
contribution of a coordinate to the joint relative entropy
when it is revealed first and when it is revealed last.

\paragraph{Spectral and entropic independence.}
Anari, Liu and Oveis Gharan~\cite{ALO20} introduced the
notion of \emph{spectral independence} as a tool for
establishing rapid mixing of Glauber dynamics.
Subsequently, Anari, Jain, Koehler, Pham and
Vuong~\cite{AJKPV21} introduced an entropy analogue of
spectral independence, called \emph{entropic independence}.
It bounds the sum of the relative entropies of the marginal
distributions in terms of the joint relative entropy.

\paragraph{From entropic independence to entropy tensorisation.}
We use the chain rule to identify the contribution of
each coordinate to the joint relative entropy.

\begin{definition}[Chain rule for relative entropy
{\cite[Theorem~2.5.3]{CT06}}]
\label{def:chain-rule}

Let $\rho$ and $\mu$ be joint distributions of a pair
$(Y,Z)$ with $\operatorname{supp}(\rho)\subseteq
\operatorname{supp}(\mu)$. Both $Y$ and $Z$ may be vectors
of finite-valued random variables. Write $\rho_Y$ and
$\mu_Y$ for the marginals of $Y$, and $\rho_Z(\cdot\mid y)$
and $\mu_Z(\cdot\mid y)$ for the conditional distributions
of $Z$ given $Y=y$. Then
\begin{equation}
\label{eq:chain-rule}
\begin{aligned}
    D_{\mathrm{KL}}(\rho\Vert\mu)
    &=
    \underbrace{
        D_{\mathrm{KL}}(\rho_Y\Vert\mu_Y)
    }_{\text{Marginal relative entropy of }Y}
    \\[6pt]
    &\quad+
    \underbrace{
        \mathbb{E}_{y\sim\rho_Y}
        \left[
        D_{\mathrm{KL}}\big(
        \rho_Z(\cdot\mid y)
        \Vert
        \mu_Z(\cdot\mid y)
        \big)
        \right]
    }_{\text{Expected conditional relative entropy of }
       Z\text{ given }Y}.
\end{aligned}
\end{equation}

\end{definition}
First we compare the marginals on $Y$. We then compare
the conditional distributions of $Z$ given the same value
of $Y$, averaging over $Y\sim\rho_Y$.

Return to the $n$ coordinates $X_1,\ldots,X_n$.
Let $V=[n]$ and let $\rho$ be any distribution with
$\operatorname{supp}(\rho)\subseteq\operatorname{supp}(\mu)$.
Write $D=D_{\mathrm{KL}}(\rho\Vert\mu)$.
Suppose we reveal the coordinates one at a time.
By repeatedly applying the chain rule~\eqref{eq:chain-rule},
we can express $D$ as a sum of $n$ terms. The sum is independent of the
order, but the contribution of coordinate $i$ can depend
on which coordinates we reveal before it.

\begin{itemize}
    \item \emph{Revealing coordinate $i$ first.}
    We compare the marginal distributions $\rho_i$ and $\mu_i$
    of $X_i$. The contribution of coordinate $i$ to $D$ is
    \[
        M_i := D_{\mathrm{KL}}(\rho_i\Vert\mu_i).
    \]

    \item \emph{Revealing coordinate $i$ last.}
    We have already revealed $X_{-i}$. The contribution of
    coordinate $i$ to $D$ is now the expected relative entropy
    between the two conditional distributions of $X_i$,
    \[
        e_i :=
        \mathbb{E}_{x_{-i}\sim\rho_{-i}}
        \left[
        D_{\mathrm{KL}}\big(
        \rho_i(\cdot\mid x_{-i})
        \Vert
        \mu_i(\cdot\mid x_{-i})
        \big)
        \right].
    \]
\end{itemize}

We say that $\mu$ satisfies \emph{entropic independence} with
constant $A$ if, for every such $\rho$,
\begin{equation}
    \label{eq:ei}
    \sum_{i\in V} M_i \leq A D.
\end{equation}
We say that $\mu$ satisfies \emph{approximate entropy
tensorisation}, also called \emph{single-coordinate
factorisation}, with constant $C$ if, for every such $\rho$,
\begin{equation}\label{eq:et}
    D \leq C\sum_{i\in V} e_i.
\end{equation}

For a product distribution $\mu$, both inequalities hold
with constant $1$, giving
\[
    \underbrace{\sum_{i\in V}M_i}
    _{\text{Marginal relative entropies}}
    \;\leq\;
    \underbrace{D}
    _{\text{Joint relative entropy}}
    \;\leq\;
    \underbrace{\sum_{i\in V}e_i}
    _{\text{Expected conditional relative entropies}}.
\]

\paragraph{Pinnings.}
A \emph{pinning} fixes the coordinates in a set $S\subseteq V$
to values $x_S=(x_i)_{i\in S}$. It is \emph{feasible} if
$\mu(X_S=x_S)>0$, or equivalently, if $x_S$ extends to a
feasible configuration. The coordinates in $V\setminus S$
are \emph{free}. We say that an inequality such as~\eqref{eq:ei}
or~\eqref{eq:et} holds \emph{uniformly} if it holds with
the same constant for the conditional distribution on the free
coordinates after every feasible pinning, including the empty
pinning.

Even for distributions that assign positive probability to
every configuration, uniform entropic independence alone
guarantees neither a tensorisation constant independent of $n$
nor polynomial mixing time for single-coordinate Glauber
dynamics. This motivates the following question.

\begin{quote}
\emph{Under what additional conditions does uniform
entropic independence imply approximate entropy
tensorisation with a constant independent of the
number of coordinates?}
\end{quote}

\paragraph{From individual coordinates to blocks.}
A set of coordinates is called a \emph{block}. A \emph{block
update} keeps the values outside the block fixed and jointly
resamples the coordinates in the block from their conditional
distribution under $\mu$.

Suppose entropic independence holds uniformly with a fixed
constant $A$ and $n\geq\lceil A\rceil$. It follows from
Anari et al.~\cite[Theorem~5]{AJKPV21} that updating
a uniformly random block of $\lceil A\rceil$ coordinates
reduces relative entropy by an $\Omega_A(n^{-A})$ fraction
per update. How can we pass from block updates to updates
of a single coordinate?

Chen, Liu and Vigoda~\cite{CLV23} establish approximate
entropy tensorisation for bounded-degree spin systems
satisfying spectral independence and a uniform lower bound
on positive conditional marginal probabilities.
Their tensorisation constant depends on both the maximum
degree and this lower bound. For proper graph colourings,
the number of colours may grow with the maximum degree,
making individual colour probabilities arbitrarily small.

\input{approach}

\subsection{Distribution testing via entropy
tensorisation}

Blanca, Chen, \v{S}tefankovi\v{c} and Vigoda~\cite{BCSV23}
study \emph{identity testing} in the coordinate conditional
sampling model. Given a known distribution $\mu$ and sampling
access to an unknown distribution $\rho$, the objective is to
distinguish, with probability at least $2/3$, between
$\rho=\mu$ and $\|\rho-\mu\|_{\mathrm{TV}}\geq\varepsilon$
for a given $0<\varepsilon<1$.

The algorithm has access to two sampling oracles.
\begin{itemize}
    \item A \emph{general sampling oracle} returns independent
    samples from $\rho$.
    \item A \emph{coordinate conditional sampling oracle}
    takes a coordinate $i$ and values $x_{-i}$ with
    $\rho_{-i}(x_{-i})>0$ and returns a sample from
    $\rho_i(\cdot\mid x_{-i})$.
\end{itemize}

Suppose that $\mu$ satisfies~\eqref{eq:et} with constant $C$
and $\operatorname{supp}(\rho)\subseteq\operatorname{supp}(\mu)$.
If $\|\rho-\mu\|_{\mathrm{TV}}\geq\varepsilon$, then
tensorisation and Pinsker's inequality~\eqref{eq:pinsker} give
\begin{equation}
    \label{eq:testing-tensorisation}
    \frac{1}{n}\sum_{i\in V} e_i
    \geq \frac{D}{Cn}
    \geq \frac{2\varepsilon^2}{Cn}.
\end{equation}
The left-hand side is the same average that controls entropy
contraction for \GL. To test for a discrepancy, the algorithm
draws $X\sim\rho$ and independently chooses $i$ uniformly
from $V$. It then compares $\rho_i(\cdot\mid X_{-i})$ with
$\mu_i(\cdot\mid X_{-i})$, reducing the problem to
one-dimensional tests.

\paragraph{Application to proper graph colourings.}
Let $G$ have maximum degree $\Delta$, fix $\delta>0$, and
suppose $q\geq\max\{\Delta+2,(1+\delta)\Delta\}$.
For the uniform distribution $\mu$ on proper $q$-colourings
of $G$, each available colour has conditional probability at
least $1/q$. By Corollary~\ref{pottscor}, the tensorisation
constant depends only on $\delta$.

Suppose $\rho$ is supported on proper $q$-colourings and $q$
is polynomially bounded in $n$. Applying the testing algorithm
of Blanca et al.~\cite[Theorem~4.1 and Lemma~4.3]{BCSVfull}
with the support condition in~\cite[Remark~3]{BCSV23}
gives a query complexity of
\[
    \widetilde{O}\!\left(
        \frac{Cn\sqrt{q}}{\varepsilon^2}
    \right)
    = \widetilde{O}_{\delta}\!\left(
        \frac{n\sqrt{q}}{\varepsilon^2}
    \right).
\]

%% file: approach.tex
\subsection{Our approach}
\label{sec:our-approach}

Our approach follows a standard two-step strategy in the
literature.\footnote{See, for example,
\cite[Lemma~2.3]{CLV23} and
\cite[Theorem~3.2]{BCCPSV21}.}
We first establish \emph{block factorisation of entropy}
and then use it to prove single-coordinate
factorisation~\eqref{eq:et}.

The challenge is to keep the tensorisation constant bounded
when a coordinate interacts with many other coordinates. For the four
sampling problems on graphs considered here, we seek a constant
independent of both the number of vertices $n$ and the maximum
degree $\Delta$ of the graph.
We use proper colourings as our running example.

\paragraph{Random restrictions.}
A \emph{random restriction} leaves a random block $U\subseteq V$
free and pins the coordinates outside $U$. Write
\[
    X_U=(X_i)_{i\in U}
    \qquad\text{and}\qquad
    X_{-U}=(X_i)_{i\in V\setminus U}.
\]

How much of the joint relative entropy $D$ remains on the
free coordinates? To answer this question, we first fix $U$.
\begin{definition}[Expected conditional relative entropy]
\label{def:rr-conditional-kl}
For each choice of pinned values $x_{-U}$, compare the
conditional distributions of $X_U$ under $\rho$ and $\mu$.
The \emph{expected conditional relative entropy} on $U$ is
\[
    D_U :=
    \mathbb{E}_{x_{-U}\sim\rho_{-U}}
    \left[
    D_{\mathrm{KL}}\!\left(
        \rho(X_U\in\cdot\mid X_{-U}=x_{-U})
        \,\Big\Vert\,
        \mu(X_U\in\cdot\mid X_{-U}=x_{-U})
    \right)
    \right].
\]
\end{definition}

\paragraph{What does a block update remove?}
Applying the chain rule~\eqref{eq:chain-rule} with
$Y=X_{-U}$ and $Z=X_U$ gives
\begin{equation}
\label{eq:rr-chain-rule}
    D =
    D_{\mathrm{KL}}(\rho_{-U}\Vert\mu_{-U})
    + D_U.
\end{equation}
A block update preserves the marginal distribution of $X_{-U}$
and replaces the conditional distribution of $X_U$ by that
under $\mu$. In~\eqref{eq:rr-chain-rule}, the first term stays
the same and the second becomes zero. The decrease in
relative entropy is therefore exactly $D_U$.

For $U=V$ the decrease is $D_V=D$. For $U=\{i\}$ it is
$D_{\{i\}}=e_i$, the contribution of coordinate $i$ when
revealed last.

This explains why tensorisation implies entropy contraction.
By convexity, the decrease in relative entropy after one step
of \GL is at least the average decrease over the $n$ possible
choices of coordinate. By~\eqref{eq:et}, this average is at
least $D/(Cn)$, as required in~\eqref{eq:entropy-contraction}.

\begin{definition}[Block factorisation of entropy]
\label{def:rr-factorisation}
Fix a distribution on subsets $U\subseteq V$.
We say that $\mu$ satisfies
\emph{block factorisation of entropy} with constant $K$
if, for every $\rho$ with
$\operatorname{supp}(\rho)\subseteq\operatorname{supp}(\mu)$,
\begin{equation}
\label{eq:rr-block}
    D \leq K\,\mathbb E_U[D_U].
\end{equation}
\end{definition}

\paragraph{Step 1. Block factorisation of entropy.}
For each of the four sampling problems, we choose $U$ independently
of the configuration. We leave each coordinate free with probability
$p$, independently of all the others, and pin it with probability
$1-p$. The number of free coordinates has the binomial
distribution with parameters $n$ and $p$, so $\mathbb E_U[|U|]=pn$.

There are two expectations in~\eqref{eq:rr-block}.
For fixed $U$, we average over $x_{-U}\sim\rho_{-U}$
to obtain $D_U$ (Definition~\ref{def:rr-conditional-kl}).
We then average $D_U$ over the choice of $U$.

Suppose we pin just one coordinate $i$. By
\eqref{eq:rr-chain-rule}, the loss of relative entropy is
\[
    D-D_{V\setminus\{i\}}=M_i.
\]
If we choose $i$ uniformly, the expected loss is
$\frac1n\sum_{i\in V}M_i\leq AD/n$ by
entropic independence~\eqref{eq:ei}. If this inequality
holds uniformly, we can apply it after any feasible pinning.
Thus, when $s$ coordinates remain free, revealing a uniformly
chosen free coordinate removes at most an $A/s$ fraction
of the remaining relative entropy in expectation.

Conditional on pinning exactly $k$ coordinates, every set of
$k$ coordinates is equally likely. Equivalently, we pin the
first $k$ coordinates in a uniformly random ordering of $V$.
At each step, the next coordinate is uniform among those still
free, so the same estimate applies at every step.

\begin{lemma}[Relative entropy on the free coordinates]
\label{lem:rr-retention-intro}
Suppose $\mu$ satisfies uniform entropic independence with
constant $A$. If each coordinate remains free independently
with probability $p\in(0,1]$, then
\[
    \mathbb E_U[D_U]\geq p^A D.
\]
\end{lemma}

\noindent
Thus~\eqref{eq:rr-block} holds with $K=p^{-A}$.
We prove Lemma~\ref{lem:rr-retention-intro} in
Section~\ref{retained}.

\paragraph{Step 2. From blocks to individual coordinates.}

We seek a constant $B$ such that, for every admissible $\rho$,
the expected decrease in relative entropy from a random block
update is at most $B$ times the sum of the decreases $e_i$
from updating each coordinate separately.
Combining this upper bound with Lemma~\ref{lem:rr-retention-intro}
gives tensorisation~\eqref{eq:et} with $C=B/p^A$.
\[
    p^A D
    \;\leq\;
    \mathbb E_U[D_U]
    \;\leq\;
    B\sum_{i\in V}e_i
    \qquad\Longrightarrow\qquad
    D\;\leq\;
    \frac{B}{p^A}\sum_{i\in V}e_i.
\]

In Step~2 we control interactions between free coordinates.
A smaller $p$ leaves fewer such pairs on average, but increases
$p^{-A}$ in Step~1. We seek $p>0$, $A$ and $B$
independent of $n$ and $\Delta$.

One might seek a common tensorisation constant for all
conditional distributions on $U$ (see
\href{https://arxiv.org/pdf/2411.03413v3\#page=25}
{Chen, Chen, Yin and Zhang, Lemma~3.13}).
For fixed $0<p<1$, $\Pr(U=V)=p^n$ is exponentially small but positive.
A bound for \emph{every} $U$ must cover $U=V$, where it is
precisely~\eqref{eq:et} for $\mu$ itself.
In Step~2, however, $U=V$ contributes only $p^nD$ to
$\mathbb E_U[D_U]$. We bound $D_U$ by a weighted sum of the
$e_i$. Each weight may depend on $U$ and need only be at most
$B$ in expectation.

To bound the expected weights, we study \emph{conditional influences}.
Once the coordinates outside $U$ are pinned, we measure how much
pinning one free coordinate changes the conditional distribution
of another. Our main result, Theorem~\ref{master}, specifies
which bounds on these influences suffice to pass from block
factorisation to single-coordinate factorisation. We require
block factorisation and the influence bounds to hold with the
same constants after every feasible pinning.

\paragraph{Why the degree matters.}
To illustrate the challenge in Step~2, consider the uniform
distribution $\mu$ on proper $q$-colourings of a graph
$G=(V,E)$ of maximum degree $\Delta$. Each coordinate is the
colour of a vertex. A free vertex of degree $\Delta$ has
$p\Delta$ free neighbours in expectation, each of which can
rule out a colour. For fixed $p$, how can we keep $B$ bounded
as $\Delta$ grows?

We first identify which free vertices can still influence one
another. In Figure~\ref{fig:rr-free}, for example, vertices $3$
and $4$ share a neighbour $a$. Once we pin $a$, its colour
restricts both vertices, but a change at $3$ can no longer
affect $4$ through $a$. Pinning both $a$ and $b$ leaves three
connected components in the subgraph $G[U]$ induced by the free vertices.

\begin{figure}[H]
    \centering
    \includegraphics[
        draft=false,
        width=0.63\linewidth
    ]{free-components.pdf}
    \caption{The colour pinned at $a$ is unavailable at $1$, $3$ and $4$.
    The colour pinned at $b$ is unavailable at $5$ and $6$.}
    \label{fig:rr-free}
\end{figure}

For \emph{every} choice of $U$, the colourings of the components
of $G[U]$ are conditionally independent under $\mu$ given
$X_{-U}$. Once the pinned colours are fixed, no constraint
links two components. Applying tensorisation to the three
components in Figure~\ref{fig:rr-free} gives
\[
    D_U \leq D_{C_1}+D_{C_2}+D_{C_3}.
\]

Here each $D_{C_j}$ conditions on \emph{all} vertices
outside $C_j$, including the other two components.
No independence assumption on $\rho$ is needed.

Chen, Liu and Vigoda~\cite[Lemmas~4.1--4.3]{CLV23} bound each
component's contribution by a weighted sum of the $e_i$ over
its vertices. The coefficients grow with the component size.
They choose $\lceil\theta n\rceil$ free vertices uniformly at
random. For sufficiently small $\theta$, the probability that
a given vertex belongs to a component of size $k$ decays
exponentially in $k$.

For $\Delta\geq 3$, Lemma~2.3 of~\cite{CLV23} requires
$\theta\leq b^2/(12\Delta)$, where $b$ is a lower bound on
positive conditional marginal probabilities. Before any pinning,
each colour has probability $1/q$ at each vertex, so $b\leq 1/q$.
This sufficient condition forces $\theta$ to shrink as $\Delta$ grows.

Can we leave a constant fraction of the vertices free in expectation
even when many of them lie in one connected component?

\paragraph{How can one free vertex influence another?}
Fix a feasible pinning $X_{-U}=x_{-U}$ and two distinct free
vertices $i,j\in U$. Compare the probability that $i$ receives
colour $a$ before and after we pin $j$ to a feasible colour $b$,
\[
    \mu(X_i=a\mid X_{-U}=x_{-U})
    \qquad\text{and}\qquad
    \mu(X_i=a\mid X_{-U}=x_{-U},\,X_j=b).
\]
The vertices in $U\setminus\{i,j\}$ remain free, so the effect
of pinning $j$ can reach $i$ through them.

\paragraph{Why start with direct influence?}
For proper colourings, we can bound the \emph{direct influence}
of $j$ on $i$ by counting available colours. Fix the colours of
all vertices except $i$ and $j$. Compare the conditional distributions
at $i$ for two distinct feasible colours at $j$. Define
\[
 d_{i\leftarrow j}
   := \max_{\substack{
        x_{-i},\,y_{-i}\in\operatorname{supp}(\mu_{-i})\\
        x_j\ne y_j,\quad x_k=y_k\ \forall k\notin\{i,j\}}}
      \bigl\|\mu_i(\cdot\mid x_{-i})-
              \mu_i(\cdot\mid y_{-i})\bigr\|_{\mathrm{TV}}.
\]
If no such pair exists, set $d_{i\leftarrow j}=0$.
We define $J_{ij}:=\max\{d_{i\leftarrow j},d_{j\leftarrow i}\}$
before choosing $U$. Thus $J_{ij}$ bounds the direct influence
in either direction under every feasible pinning.

Given $x_{-i}$, the colour at $i$ is uniform over at least
$q-\deg(i)$ available colours. Recolouring a neighbour can remove
at most one colour and add at most one. Thus, for $q>\Delta$,
\[
    J_{ij}=0\quad\text{if }ij\notin E,
    \qquad
    J_{ij}\leq\frac{1}{q-\Delta}\quad\text{if }ij\in E.
\]
The inequality can be strict. Summing over neighbours gives
$\sum_{j\ne i}J_{ij}\leq\Delta/(q-\Delta)$.

\paragraph{How does pairwise dependence differ?}
For direct influence, we fix all colours outside $\{i,j\}$.
For \emph{pairwise dependence}, we fix only the colours outside
$U$ and ask how much the colour of $j$ tells us about the colour of $i$.

Consider a uniformly random proper $q$-colouring of the path
$i$--$k$--$j$. Fixing the colour of $k$ makes the endpoint colours
independent. With $k$ free, learning that $j$ has colour $a$ raises
the probability that $i$ has colour $a$ from $1/q$ to $1/(q-1)$,
even though $J_{ij}=0$.

We measure pairwise dependence by \emph{maximal correlation}
(see~\eqref{pair}). Corollary~\ref{main} requires it to be at most
$r<1$ under every feasible pinning. It also requires bounds on the
sum of direct influences, which may exceed~$1$, and on the factor
by which further pinning can increase a marginal probability.

In Section~\ref{paths}, we use these bounds to control how influence
spreads through free blocks. Together with uniform entropic
independence, they yield approximate entropy tensorisation for
proper colourings, weighted list colourings and weighted list Potts models.

\paragraph{Why does a factor of $p$ appear?}
The pinned neighbours of $i$ still restrict its available colours.
Their colours are fixed throughout the comparison.
Writing $N(i)$ for the neighbours of $i$, we sum the bounds
on direct influence over its free neighbours,
\[
    S_i(U):=\sum_{j\in U\setminus\{i\}}J_{ij}
           =\sum_{j\in N(i)\cap U}J_{ij}.
\]
Here we sum over vertices. The sum over colours appears
in the total variation distance in Definition~\ref{Def:TV-distance}.

Condition on $i$ being free. By independence, each neighbour
$j$ still has probability $p$ of being free. Its contribution
to $S_i(U)$ is $J_{ij}$ if it is free and zero if it is pinned.
Its expected contribution is therefore $pJ_{ij}$.
For $\Delta>0$ and $q\geq(1+\delta)\Delta$ with $\delta>0$,
linearity of expectation gives
\begin{align*}
    \mathbb E_U[S_i(U)\mid i\in U]
      &= \sum_{j\in N(i)}J_{ij}\Pr(j\in U\mid i\in U) \\
      &= p\sum_{j\in N(i)}J_{ij}
       \leq \frac{p\Delta}{q-\Delta}
       \leq \frac{p}{\delta}.
\end{align*}
The last inequality uses $q-\Delta\geq\delta\Delta$.
A free vertex of degree $\Delta$ has $p\Delta$ free neighbours
in expectation. Their expected total direct influence is at most
$p/\delta$, which we can make small by choosing $p$ as a
function of $\delta$ alone.

\paragraph{Why is the expectation alone insufficient?}
For a particular choice of $U$, many more neighbours of $i$
may be free than expected. In fact, conditional on $i\in U$,
all its neighbours remain free with probability $p^{\deg(i)}$.
On that event $S_i(U)=\sum_{j\in N(i)}J_{ij}$, and our
upper bound is $1/\delta$, which can be large.
We must account for such choices of $U$ in our bound on $D_U$.

\paragraph{Grouping strongly interacting vertices.}
A large sum can arise from a few strong influences or from many
weak ones. We compare $J_{ij}$ itself with a threshold $\zeta>0$.
Call an edge $ij$ \emph{strong} if $J_{ij}>\zeta$ and
\emph{weak} if $J_{ij}\leq\zeta$.
Form an auxiliary graph $H_U$ on the free vertices by keeping
only the strong edges of $G[U]$.
We first group the free vertices into the connected components
of $H_U$. Each component is a candidate for a regular block.
An isolated vertex forms a component by itself.

\begin{figure}[H]
    \centering
    \includegraphics[
        draft=false,
        width=0.75\linewidth
    ]{weak-influences.pdf}
    \caption{The same six free vertices with different edges.
    The solid edges form $H_U$. Its components are
    $B_1=\{1,2,3\}$, $B_2=\{4,5\}$ and $B_3=\{6\}$.
    The dashed edges belong to $G[U]$ and can make the blocks
    dependent.}
    \label{fig:rr-weak}
\end{figure}

\paragraph{Regular blocks and exceptional vertices.}
We assign each free vertex $i$ a \emph{boundary score}
$z_i(U)\in[0,1]$ and set $z_i(U)=0$ outside $U$.
Each component of $H_U$ has a common score. A score of $1$
makes all its vertices \emph{exceptional}. Otherwise it forms
a \emph{regular block} of size at most $m$, for an integer $m\geq 1$.

For each regular block, Lemma~\ref{erasure} bounds the sum of
$J_{ij}$ over edges to free vertices outside the block by a small
constant. Multiplying each $J_{ij}$ by the score of the outside
vertex gives a sum bounded by the same constant times the block's
score. This controls indirect influences, such as that of $3$ on
$6$ through $4$ and $5$ in Figure~\ref{fig:rr-weak}.

\paragraph{Why is the expected score small?}
For illustration, take $m=1$. Each regular block is a single
vertex. The total direct influence from free neighbours gives
\[
 z_i(U)=\min\{1,S_i(U)/\zeta\}\quad(i\in U),
 \qquad
 \mathbb E_U[z_i(U)]\leq\frac{p^2}{\zeta}\sum_{j\ne i}J_{ij}.
\]
The factor $p^2$ appears because both $i$ and $j$ must be free.
For larger $m$, Lemma~\ref{erasure} bounds $z_i(U)$ by a sum
over ways of growing a connected set from $i$. Each step adds
a new vertex adjacent to the set. After $m$ steps, all $m+1$
vertices must be free for the term to contribute.
Since the total direct influence on each vertex is bounded,
the sum of the weights of all these choices is bounded
independently of $n$ and $\Delta$. Hence
$\mathbb E_U[z_i(U)]=O(p^{m+1})$.

\paragraph{Allowing dependence between blocks.}
In Figure~\ref{fig:rr-weak}, vertex $3$ is a \emph{separator}.
Pinning it separates $\{1,2\}$ from $\{4,5,6\}$.
\href{https://arxiv.org/pdf/2307.08212v1\#page=8}{Chen}
uses separators recursively and bounds the entropy on each
separator or its neighbourhood. We keep $3$ free and account
for its influence across the weak edge to $4$.

In \href{https://arxiv.org/pdf/2503.19419v1\#page=9}{Theorem~2.8},
Caputo, Chen and Parisi study weak interactions between fixed
components under a spectral bound. Their setting
allows hard constraints within components and finite interaction
potentials between them. For proper colourings, even a weak edge
between blocks forbids its endpoints from receiving the same colour.

\paragraph{Accounting for exceptional vertices.}
Resample all regular vertices jointly, keeping the other values
fixed. We bound the drop in relative entropy by $\sum_j g_j(U)e_j$.
The weight $g_j(U)$ tells us how much the conditional relative
entropy $e_j$ at vertex $j$ contributes to this bound.
It is zero unless $j$ is regular.
After this update the single-coordinate conditional relative
entropies at regular vertices vanish. To bound those at exceptional
vertices, we consider each in turn with the regular vertices free
and all other exceptional vertices pinned. Summing these bounds
gives $\sum_j b_j(U)e_j$, where the $e_j$ still refer to the
distribution \emph{before} the update. We define $g_j(U)$ and
$b_j(U)$ in~\eqref{good} and~\eqref{bad}, respectively.

Even a regular vertex $j$ may receive contributions from many
exceptional vertices. Section~\ref{sec:score-columns} bounds
their sum by $C_1 z_j(U)$. Choosing $m+1>A$ and then taking
$p$ sufficiently small gives
\[
   \mathbb E_U[g_j(U)]\leq B_*,
   \qquad
   \mathbb E_U[b_j(U)]\leq C_1\mathbb E_U[z_j(U)]
     \leq C_2p^{m+1}\leq \tfrac12 p^A.
\]
Here $B_*,C_1,C_2$ are fixed before we choose $p$, and
$p^{m+1}/p^A$ tends to zero as $p$ decreases to zero.

\paragraph{Obtaining a uniform constant.}
For this illustration, suppose the optimal tensorisation constant
$C_*$ over all feasible pinnings is finite. It may depend on $n$
and $\Delta$. Section~\ref{sec:global} avoids this assumption by induction.

Fix any feasible pinning and let $V'$ be the coordinates free
before the random restriction. Apply tensorisation on $U$ after
the regular vertices have been resampled, conditional on the
values outside $U$. Adding back the drop in relative entropy gives
\[
 D_U\leq\sum_{j\in V'}\bigl(g_j(U)+C_*b_j(U)\bigr)e_j.
\]
Averaging over $U$ and using Step~1 yields
\[
 p^A D\leq\mathbb E_U[D_U]
 \leq\left(B_*+\tfrac12 p^A C_*\right)\sum_{j\in V'}e_j.
\]
Since this holds for every pinning and every admissible $\rho$,
\[
 C_*\leq \frac{B_*}{p^A}+\frac{C_*}{2}
 \qquad\Longrightarrow\qquad
 C_*\leq \frac{2B_*}{p^A}.
\]
Thus we can take $B=2B_*$ in Step~2.
For uniform proper colourings with
$q\geq\max\{\Delta+2,(1+\delta)\Delta\}$ and fixed $\delta>0$,
we can choose $A$, $B_*$ and $p$ as functions of $\delta$ alone.
The resulting tensorisation bound is independent of both $n$ and
$\Delta$.

\paragraph{Mutual preferences.}
On the complete graph, each person chooses one other person or
abstains. If $j$ chooses $i$, only $i$ can form a rewarded pair
with $j$. Theorem~\ref{master} lets us account for this by first
summing the effects of a given choice by $j$ on the other people
and then taking the maximum over $j$'s possible choices.
We leave each person free independently with probability $1/2$
and put each free person in a separate block. For any fixed
$0<\delta<1$ and rewards $1\leq R\leq n^{1-\delta}$, this gives
a tensorisation constant independent of $n$ (Corollary~\ref{choiceapp}).

So far, we have used entropy tensorisation to analyse sampling
from $\mu$. Can we also use it to detect whether a distribution
is far from $\mu$ by examining one coordinate at a time?

%% file: Appendix.tex
\section{Reversibility and non-negative eigenvalues of
Glauber dynamics}
\label{App:GL}

\begin{definition}[Reversibility]
\label{Def:reversibility}
A Markov chain with transition matrix $P$ and stationary
distribution $\mu$ is said to be \emph{reversible} with
respect to $\mu$ if, for every $x,y\in\mathcal X$,
\[
    \mu(x)P(x,y)=\mu(y)P(y,x).
\]
These equalities are referred to as the
\emph{detailed balance equations}.
\end{definition}

Let $\mu$ be a distribution on a finite product space and
let $\mathcal X=\operatorname{supp}(\mu)$. Write $P_i$
for the transition matrix of the heat-bath update at
coordinate $i$. The transition matrix of random-scan
Glauber dynamics is
\[
    P=\frac{1}{n}\sum_{i=1}^n P_i.
\]
Both properties follow from a single observation about
the configurations immediately before and after an update.

\paragraph{Reversibility.}

Fix $i$. Draw $X$ from $\mu$ and let $Y$ be the
configuration obtained by updating coordinate $i$ of $X$.
The two configurations agree outside $i$. Conditional
on $X_{-i}$, the values $X_i$ and $Y_i$ are independent
draws from the same distribution
$\mu_i(\cdot\mid X_{-i})$. Hence interchanging $X$
and $Y$ leaves their joint distribution unchanged.
For all $x,y\in\mathcal X$, this gives
\[
    \mu(x)P_i(x,y)
    =\Pr(X=x,Y=y)
    =\Pr(X=y,Y=x)
    =\mu(y)P_i(y,x).
\]
Averaging over $i$ gives detailed balance for $P$.
In particular, $\mu$ is stationary.

\paragraph{The action of an update on a function.}

Let $f:\mathcal X\to\mathbb R$ assign a real number to
each configuration. We view $f$ as a column vector with
one entry per configuration. The entry of $P_i f$ at $x$
is the expected value of $f$ after updating $i$ from $x$.
Thus
\[
    (P_i f)(x)
    =\sum_{y\in\mathcal X} P_i(x,y)f(y)
    =\mathbb E_\mu[f(X)\mid X_{-i}=x_{-i}].
\]

\paragraph{Non-negative eigenvalues.}

For the pair $(X,Y)$ above, conditional independence
and the equality of the two conditional distributions
give
\begin{align*}
    \mathbb E_\mu[f(X)(P_i f)(X)]
    &=\mathbb E[f(X)f(Y)]\\
    &=\mathbb E_\mu\!\left[
        \bigl(\mathbb E_\mu[f(X)\mid X_{-i}]\bigr)^2
      \right]\\
    &\geq 0.
\end{align*}

By reversibility, $P$ is self-adjoint in the inner
product
\[
    \langle f,g\rangle_\mu
    =\mathbb E_\mu[f(X)g(X)].
\]
Its eigenvalues are therefore real. For any eigenvalue
$\lambda$, choose a non-zero real eigenfunction $f$
with $Pf=\lambda f$. Averaging the preceding identity
over $i$ gives
\[
    \lambda\,\mathbb E_\mu[f(X)^2]
    =\frac{1}{n}\sum_{i=1}^n
      \mathbb E_\mu\!\left[
        \bigl(\mathbb E_\mu[f(X)\mid X_{-i}]\bigr)^2
      \right]
    \geq 0.
\]
Since $\mu$ is positive on $\mathcal X$, we have
$\mathbb E_\mu[f(X)^2]>0$, so $\lambda\geq 0$.

Consequently, if the chain is irreducible and has
at least two states,
\[
    \operatorname{gap}_*(P)
    =\operatorname{gap}(P)
    =1-\lambda_2,
    \qquad
    t_{\mathrm{rel}}
    =\frac{1}{1-\lambda_2}.
\]